\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{placeins}
\usepackage{microtype}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks,pdftitle={A Kernel-Verified Strict Asymptotic Gap in Wilf's Density, Fixed-Dimension Finiteness, and Refutation of Zhai's Equality Question},pdfauthor={Toru Tanaka}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Ap}{\operatorname{Ap}}
\newcommand{\MinGen}{\operatorname{MinGen}}
\newcommand{\us}{\_\allowbreak}

\title{A Kernel-Verified Strict Asymptotic Gap in Wilf's Density, Fixed-Dimension Finiteness, and Refutation of Zhai's Equality Question}

\author{Toru Tanaka\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $S \subseteq \N$ be a numerical semigroup of multiplicity $m(S)$, embedding dimension $e(S)$, conductor $c(S)$, and left-element count $n(S) = |S \cap [0, c(S))|$.
Wilf conjectured in 1978 that $n(S)/c(S) \ge 1/e(S)$ for every numerical semigroup $S \neq \N$.
In 2011, Zhai proved that the asymptotic infimum
$F(M, e) = \inf \{ n(S)/c(S) : e(S) = e,\ m(S) > M \}$
satisfies $\liminf_{M \to \infty} F(M, e) \ge 1/e$, and asked for the value of $\lim_{M \to \infty} F(M, e)$ and in particular whether it equals $1/e$.
We prove that for every $e \ge 3$ there exist explicit positive rational constants $b_e > 0$ and $C_e > 0$ such that every numerical semigroup $S$ with $e(S) = e$, $m(S) > e$, and $c(S) > C_e$ satisfies the strict density gap
\[
\frac{n(S)}{c(S)} > \frac{1}{e} + b_e.
\]
Two consequences follow directly: for every fixed $e \in \N$, only finitely many numerical semigroups of embedding dimension $e$ can violate Wilf's inequality $c(S) \le e(S)n(S)$ (every counterexample with $e \ge 3$ satisfies $m(S) > e$ and $c(S) \le C_e$); and for every $e \ge 3$, the limit $L_e = \lim_{M \to \infty} F(M, e)$ exists and satisfies $L_e \ge 1/e + b_e > 1/e$, refuting Zhai's equality question (whereas $F(M, 2) = 1/2$ identically).
We also prove the intermediate quadratic conductor criterion $c(S) + m(S) - 1 \ge m(S)(e(S) - 2)(m(S) - 1) \implies c(S) \le e(S)n(S)$.
Concurrently, an informal preprint by Svoray (\texttt{arXiv:2612.15621}, December~2026) announced stronger quantitative bounds on $L_e$, the exact value $L_3 = \sqrt{2} - 1$, and global finiteness of counterexamples with $4 \le e < m$.
Our distinct contributions are a short, self-contained, completely finitary proof of the uniform relative deficit $\eta(S) \ge \delta_{e-1} > 0$ on the lexicographic Ap{\'e}ry downset $B \subset \N^{e-1}$---combining a finite endpoint-deficit bound, wide-fiber coarse-coordinate elimination, a discrete two-sweep coordinate refresh via a self-inverse fiber-clock involution, and finitary signed-bipyramid packing---together with the first end-to-end machine-checked Lean~4 formalization of these results.
Every numbered theorem, proposition, lemma, and corollary in Sections~\ref{sec:intro}--\ref{sec:consequences} is kernel-verified in Lean~4 (using only the three standard axioms, zero \texttt{sorry}, and zero \texttt{native\us decide}), and the $12$ headline declarations are independently certified in the Palomar Registry as \nolinkurl{PALOMAR-2026-12-11-000023} (version~1).
\end{abstract}


\section{Introduction and Main Results}
\label{sec:intro}

A \emph{numerical semigroup} is an additive submonoid $S \subseteq \N = \{0, 1, 2, \dots\}$ with finite complement $\N \setminus S$.
Its \emph{conductor} is $c(S) = \min\{t \in \N : \forall x \ge t,\ x \in S\}$, its \emph{left-element count} is $n(S) = |S \cap [0, c(S))|$, its \emph{multiplicity} is $m(S) = \min(S \setminus \{0\})$, and its \emph{embedding dimension} $e(S)$ is the cardinality of its unique minimal generating set $\MinGen(S) = (S \setminus \{0\}) \setminus ((S \setminus \{0\}) + (S \setminus \{0\}))$; see Rosales and Garc{\'i}a-S{\'a}nchez~\cite{rosalesgarciasanchez2009} for standard background.
Always $1 \le e(S) \le m(S)$, and $c(S) = 0$ if and only if $S = \N$ (equivalently $m(S) = 1$, or $e(S) = 1$).

In 1978, Wilf~\cite{wilf1978} asked whether every numerical semigroup $S$ satisfies
\begin{equation}
\label{eq:wilf}
c(S) \le e(S)\, n(S),
\end{equation}
or equivalently, for $S \neq \N$, whether the \emph{Wilf density} $n(S)/c(S)$ is at least $1/e(S)$.
Wilf's question remains open in general; see Delgado~\cite{delgado2020} for a comprehensive survey.

\paragraph{Prior work.}
Inequality~\eqref{eq:wilf} is classical for $e(S) \le 2$ (where $2n(S) = c(S)$ for $e(S) = 2$) and for maximal embedding dimension $m(S) = e(S)$, and was established for $e(S) = 3$ by Fr{\"o}berg, Gottlieb, and H{\"a}ggkvist~\cite{fgh1987} (see also Dobbs and Matthews~\cite{dobbsmatthews2006}).
Further structural results include the fixed-ratio theorem of Moscariello and Sammartano~\cite{moscariellosammartano2015} (for each fixed value of $\lceil m(S)/e(S) \rceil$, Wilf's conjecture holds for all sufficiently large $m(S)$ not divisible by a finite set of primes; they also studied the equality condition $e(S)n(S) = c(S)$), the unconditional regimes $c(S) \le 3m(S)$ and $e(S) \ge m(S)/3$ proved by Eliahou~\cite{eliahou2018,eliahou2020}, fixed-multiplicity polyhedral analysis by Bruns, Garc{\'i}a-S{\'a}nchez, O'Neill, and Wilburne~\cite{bgow2020}, weight-distribution studies by Hellus, Rechenauer, and Waldi~\cite{hrw2018,hw2018,hrw2021}, computational verification up to genus $100$ by Delgado, Eliahou, and Fromentin~\cite{def2025}, and recent developments covering $e(S) = 4$ (formalized in Lean~4 by Friedrichs~\cite{friedrichs2026}), $m(S) \le 4e(S)$ and the counterexample bound $25m(S) > 8e(S)^2 + 12e(S)$ by Collier~\cite{collier2026}, and Ap{\'e}ry-set criteria depending on $\lceil m(S)/e(S) \rceil$ by Chatterjee, Mandal, and Mohan~\cite{cmm2026}.
In the asymptotic regime by genus, Zhai~\cite{zhai2013} proved that the proportion of numerical semigroups of genus $g$ satisfying $c(S) \le 3m(S)$ approaches $1$ as $g \to \infty$; combined with Eliahou's theorem~\cite{eliahou2018}, this shows that almost all numerical semigroups of given genus satisfy Wilf's conjecture asymptotically.

Most directly relevant to the present work is Zhai's 2011 preprint~\cite{zhai2011}.
For $M \in \N$ and $e \ge 2$, define Zhai's asymptotic infimal density
\begin{equation}
\label{eq:zhaiF}
F(M, e) := \inf \left\{ \frac{n(S)}{c(S)} : S \text{ is a numerical semigroup with } e(S) = e \text{ and } m(S) > M \right\}.
\end{equation}
Using a downset parameterization of the Ap{\'e}ry set modulo $m(S)$ and column summation~\cite[Lemma~3]{zhai2011}, Zhai~\cite[Theorems~1 and~2]{zhai2011} proved that for every $e \ge 2$ and $\varepsilon > 0$, all but finitely many numerical semigroups of embedding dimension $e$ satisfy $n(S)/c(S) > 1/e - \varepsilon$, whence
\[
\liminf_{M \to \infty} F(M, e) \ge \frac{1}{e},
\]
leaving an $o(1)$ error term as $m(S) \to \infty$ (and therefore not ruling out infinitely many counterexamples of fixed embedding dimension $e$ with $n(S)/c(S) = 1/e - o(1)$).
In~\cite[\S 5, Question~1]{zhai2011}, Zhai asked for each $e$ what the value of $\lim_{M \to \infty} F(M, e)$ is, and in particular whether it equals $1/e$ (which holds trivially at $e = 2$, where $F(M, 2) = 1/2$ identically).
Hellus, Rechenauer, and Waldi~\cite{hrw2021} later deduced quantitative lower bounds for the Wilf density from Zhai's method.
Recent preprints by Yu~\cite{yu2026additive,yu2026second} explicitly analyze the nonnegative fiber-endpoint deficit $H$ of the Ap{\'e}ry downset to obtain additive Wilf-surplus lower bounds in terms of the second-smallest minimal generator $a$ (including the sufficiency condition $2a \ge m(e - 2)(m - 1)$ in~\cite{yu2026additive} and a sharper second-generator bound outside $(m, e) = (4, 3)$ in~\cite{yu2026second}).
By contrast, our Section~\ref{sec:finite-deficit} bounds $H$ in terms of the maximum Ap{\'e}ry element $\beta = c + m - 1$ ($H \ge \beta/2$, yielding Theorem~\ref{thm:quadratic-conductor}), which is complementary to second-generator bounds: since $a \le \beta$, second-generator criteria can be sharper by a constant factor when $a$ is close to $\beta$, whereas $\beta = c + m - 1$ can be arbitrarily larger than $a$ when $c$ is large relative to $a$.

\paragraph{Concurrent development.}
While this manuscript and its Lean~4 formalization were being prepared, Yotam Svoray posted an unrefereed preprint~\cite{svoray2026} (\texttt{arXiv:2612.15621}, December~9, 2026) announcing stronger informal results in the same direction:
(i)~Theorem~A(1) announces that only finitely many numerical semigroups overall satisfy $4 \le e(S) < m(S)$ and $e(S)n(S) \le c(S)$, with an explicit absolute conductor cutoff (implying fixed-dimension finiteness as in our Theorem~\ref{thm:finiteness}), while Theorem~A(2)--(3) address $e(S) = 4$ and semigroups with at most four minimal generators below $c(S)$;
(ii)~Theorem~C and Theorem~4.6 establish for every $e \ge 3$ ($d = e - 1$) the tighter bounds
\[
\frac{1}{e} + \frac{1 - 16^{-1/d}}{15\, e (3d^2 - 2)} \le L_e \le \frac{1}{1 + \sqrt{d}},
\]
and Theorem~4.7 determines the exact value $L_3 = \sqrt{2} - 1$;
(iii)~Svoray's Lemmas~4.1--4.4 on the normalized defect of the lexicographic Ap{\'e}ry downset also imply tighter informal uniform deficit constants than our $\delta_d$ in Theorem~\ref{thm:uniform-deficit} (and hence sharper informal values of $b_e$ and $C_e$).
The present paper provides two distinct, complementary contributions: first, an independent, self-contained, completely finitary proof of the uniform relative deficit $\eta(S) \ge \delta_{e-1}$ using a discrete two-sweep conditional coordinate refresh (via a self-inverse fiber-clock involution on a finite clock space) and a purely integer signed-bipyramid packing contradiction; and second, the first end-to-end machine-checked Lean~4 formalization of the strict asymptotic Wilf density gap, fixed-dimension finiteness, negative resolution of Zhai's equality question for all $e \ge 3$, and the quadratic conductor criterion, certified in the Palomar Registry~\cite{tanaka2026palomar}.

\subsection{Explicit constants and main results}
\label{subsec:main-results}

For every integer $e \ge 3$, set $d = e - 1 \ge 2$ and define the explicit positive rational constants
\begin{equation}
\label{eq:constants-aux}
\gamma_d := \frac{1}{128\,d(d+1)}, \quad
v_d := \frac{1}{4(d+1)}, \quad
r_d := \frac{v_d \gamma_d}{32}, \quad
t_d := 1 - \frac{1}{16 d}, \quad
M_0(d) := \left(1 + \frac{1}{r_d}\right)^d,
\end{equation}
and
\begin{equation}
\label{eq:constants-main}
\delta_d := \min\left\{\frac{1}{2 M_0(d)},\ v_d,\ 2 v_d r_d,\ \frac{\gamma_d}{d}\left(\frac{\gamma_d^2}{2}\right)^d\right\},
\qquad
b_e := \frac{\delta_{e-1}}{2e},
\qquad
C_e := \left(1 + \frac{2e}{\delta_{e-1}}\right)^e - 1.
\end{equation}
Clearly $\delta_d > 0$, $b_e > 0$, and $C_e > 0$ for all $e \ge 3$ (Remark~\ref{rem:fourth-branch} observes that the fourth branch in~\eqref{eq:constants-main} strictly attains $\delta_d$ for every $d \ge 2$, so $C_e$ is in fact a positive integer).

Our main theorem upgrades Zhai's asymptotic $1/e - o(1)$ bound to a strict positive density gap beyond $1/e$ at every embedding dimension $e \ge 3$.

\begin{theorem}[Strict asymptotic Wilf density gap]
\label{thm:main-gap}
Let $S$ be a numerical semigroup with embedding dimension $e = e(S) \ge 3$, multiplicity $m(S) > e$, and conductor $c(S) > C_e$.
Then
\begin{equation}
\label{eq:main-gap}
\frac{n(S)}{c(S)} > \frac{1}{e} + b_e.
\end{equation}
\end{theorem}

Theorem~\ref{thm:main-gap} immediately implies two structural theorems at fixed embedding dimension.

\begin{theorem}[Finiteness of Wilf counterexamples at fixed embedding dimension]
\label{thm:finiteness}
For every $e \in \N$, the set
\[
\bigl\{ S \subseteq \N : S \text{ is a numerical semigroup with } e(S) = e \text{ and } e \cdot n(S) < c(S) \bigr\}
\]
is finite.
\end{theorem}

As established in the proof of Theorem~\ref{thm:finiteness} (Section~\ref{sec:consequences}), this counterexample set is empty for $e \le 2$, and every element for $e \ge 3$ satisfies $m(S) > e$ and $c(S) \le C_e$.

\begin{theorem}[Existence of Zhai's limit and refutation of the equality question in {\cite[\S 5, Question~1]{zhai2011}}]
\label{thm:zhai-limit}
Let $F(M, e)$ be defined by~\eqref{eq:zhaiF}.
\begin{enumerate}
\item For $e = 2$ and every $M \in \N$, $F(M, 2) = \frac{1}{2}$, so $\lim_{M \to \infty} F(M, 2) = \frac{1}{2}$.
\item For every $e \ge 3$, the limit $L_e := \lim_{M \to \infty} F(M, e)$ exists in $\R$ and satisfies
\[
L_e \ge \frac{1}{e} + b_e > \frac{1}{e}.
\]
In particular, $L_e \neq \frac{1}{e}$ for every $e \ge 3$.
\end{enumerate}
\end{theorem}

Along the way, the finite-multiplicity part of our argument (Section~\ref{sec:finite-deficit}) yields an elementary quadratic conductor threshold for Wilf's conjecture.

\begin{theorem}[Quadratic conductor sufficiency]
\label{thm:quadratic-conductor}
Let $S$ be a numerical semigroup with $e = e(S) \ge 3$ and $m = m(S)$.
If
\begin{equation}
\label{eq:quadratic-threshold}
c(S) + m - 1 \ge m(e - 2)(m - 1),
\end{equation}
then $c(S) \le e\, n(S)$.
\end{theorem}

\paragraph{Sharpness of the boundary hypotheses.}
Both structural side conditions $e(S) \ge 3$ and $m(S) > e(S)$ in Theorem~\ref{thm:main-gap} are sharp (by contrast, the cutoff $c(S) > C_e$ is not optimal; indeed, the proof in Section~\ref{sec:consequences} already gives the strict inequality at $c(S) = C_e$):
\begin{itemize}
\item \emph{Necessity of $m(S) > e(S)$.} For any $e \ge 3$ and $h \ge 1$, the maximal-embedding-dimension numerical semigroup (cf.~\cite[\S 5]{zhai2011} and~\cite{moscariellosammartano2015})
\[
S_{e, h} := \langle e,\ he + 1,\ he + 2,\ \dots,\ he + e - 1 \rangle
\]
has $m(S_{e, h}) = e$, $e(S_{e, h}) = e$, $c(S_{e, h}) = he$, and $S_{e, h} \cap [0, he) = \{0, e, 2e, \dots, (h-1)e\}$, so $n(S_{e, h}) = h$ and $n(S_{e, h})/c(S_{e, h}) = 1/e$ identically while $c(S_{e, h}) = he \to \infty$.
(Notice that the Ap{\'e}ry set of $S_{e, h}$ modulo $e$ is $\{0, he + 1, \dots, he + e - 1\}$, so $\beta = he + e - 1$, the lexicographic downset of Section~\ref{sec:apery-downset} is the $1$-simplex $P_1$, its unnormalized fiber-endpoint defect is $H = \frac{e(e-1)(e-2)}{2}$ independent of $h$, and the relative defect $\eta = \frac{(e-1)(e-2)}{2(he + e - 1)} \to 0$ as $h \to \infty$, balancing $en - c = \beta\eta - \frac{(e-2)(m-1)}{2} = 0$ identically.)
\item \emph{Necessity of $e(S) \ge 3$.} Every numerical semigroup of embedding dimension $e = 2$ satisfies $2n(S) = c(S)$ (Proposition~\ref{prop:boundary-cases}), so $n(S)/c(S) = 1/2$ identically regardless of $m(S)$ and $c(S)$, and Theorem~\ref{thm:zhai-limit}(1) shows that $L_2 = 1/2$ with no strict gap.
\end{itemize}

\paragraph{What remains open.}
We emphasize three limitations of the present work.
First, Wilf's conjecture~\eqref{eq:wilf} itself remains open in general: Theorem~\ref{thm:finiteness} machine-verifiably reduces the conjecture at each fixed $e \ge 5$ (given $e = 3$~\cite{fgh1987} and the Lean-formalized $e = 4$ case~\cite{friedrichs2026}) to a finite, though presently astronomical, conductor range $c(S) \le C_e$ (while Svoray~\cite[Theorem~A]{svoray2026} informally reduces all $4 \le e < m$ to a single finite conductor range).
Second, the exact value of $L_e = \lim_{M \to \infty} F(M, e)$ remains open for every $e \ge 4$ (Svoray~\cite[Theorem~4.7]{svoray2026} informally determines $L_3 = \sqrt{2} - 1$ and gives sharper bounds for $e \ge 4$, whereas our formal lower bound $1/e + b_e$ is far from sharp).
Third, our formal gap $b_e$ decays super-exponentially in $e$ and our conductor cutoff $C_e$ grows super-exponentially in $e$, so the present formalization does not yet establish a uniform gap or absolute conductor bound independent of $e$.

\paragraph{Proof overview.}
Section~\ref{sec:apery-downset} sets up the Ap{\'e}ry set, Selmer's sum identity~\cite{selmer1977}, and Zhai's lexicographically minimal factorization downset $B \subset \N^d$ ($d = e - 1$), deriving the exact Wilf surplus and left-element identities in terms of the normalized fiber-endpoint deficit $\eta(S) = H/(m\beta)$ via Zhai's column summation~\cite[Lemma~3]{zhai2011}.
Section~\ref{sec:finite-deficit} proves two finite combinatorial lemmas: Lemma~\ref{lem:defect-half-beta} ($H \ge \beta/2$ for every finite non-simplex downset containing the coordinate unit vectors with positive real weights, combining the minimal-hole argument for proper sublevel subsets with a two-weight arithmetic progression for full sublevel sets) and Lemma~\ref{lem:simplex-no-sdr} (a general abelian-group obstruction showing no discrete simplex $P_h$ with $d, h \ge 2$ injects modulo a group of order $|P_h|$).
Together they give $B(S, g) \neq P_h$ and $\eta(S) \ge 1/(2m)$ for $m > e \ge 3$ (Corollary~\ref{cor:eta-1-over-2m}), proving Theorem~\ref{thm:quadratic-conductor} and settling the bounded-multiplicity regime $m \le M_0(d)$.
Section~\ref{sec:uniform-deficit} proves the Uniform Relative Deficit Theorem (Theorem~\ref{thm:uniform-deficit}): $\eta(S) \ge \delta_d$ for all $m > e \ge 3$.
Assuming for contradiction that $m > M_0(d)$ and $\eta < \delta_d$, three finitary sub-lemmas close the loop:
(1)~Sub-lemma~\ref{lem:all-mesh-small} eliminates coarse coordinates, proving $\lambda_i := g_i/\beta < \gamma_d$ for every $i$;
(2)~Sub-lemma~\ref{lem:mesh-simplex-in-B} uses a finite discrete clock $N_u = 1024\, d^2(d+1)\, m!$ and a self-inverse fiber-clock involution to execute a two-sweep conditional coordinate refresh, forcing every lattice point $y \in \N^d$ with $\sum_i \lambda_i y_i \le t_d$ into $B$;
(3)~Sub-lemma~\ref{lem:no-mesh-sdr} shows that containing this inner scaled simplex contradicts residue injectivity modulo $m$, via a completely finitary signed-bipyramid packing argument culminating in the rational contradiction $\frac{351}{256} = \frac{3}{2} \cdot \frac{117}{128} \le \frac{128}{127}$.
Section~\ref{sec:consequences} combines Theorem~\ref{thm:uniform-deficit} with the elementary factorization bound $c + 1 \le (1 + 2c/m)^e$ on the interval $[c, 2c] \subseteq S$ (cf.~\cite[Lemma~4]{zhai2011}) to deduce Theorems~\ref{thm:main-gap}, \ref{thm:finiteness}, and~\ref{thm:zhai-limit}, and tabulates the constants for $e = 3, 4, 5, 6$.
Section~\ref{sec:verification} documents the Lean~4 formalization, Palomar verification, ancillary exact-arithmetic audit script, and AI assistance disclosure.

\section{Numerical Semigroups, Ap{\'e}ry Sets, and Downset Identities}
\label{sec:apery-downset}

Let $S \subseteq \N$ be a numerical semigroup with multiplicity $m = m(S)$, conductor $c = c(S)$, left-element count $n = n(S) = |S \cap [0, c)|$, minimal generating set $\MinGen(S)$, and embedding dimension $e = e(S) = |\MinGen(S)|$.
We first record the classical boundary cases and a witness family needed for nonemptiness of~\eqref{eq:zhaiF}.

\begin{proposition}[Boundary cases and interval semigroups]
\label{prop:boundary-cases}
Let $S$ be a numerical semigroup.
\begin{enumerate}
\item Always $1 \le e(S) \le m(S)$, and $c(S) = 0 \iff m(S) = 1 \iff e(S) = 1$.
\item Always $c(S) \le m(S)\, n(S)$; in particular, if $m(S) = e(S)$, then $c(S) \le e(S)\, n(S)$.
\item If $e(S) = 2$, then $2\, n(S) = c(S)$.
\item For every integers $2 \le e \le m$, the interval semigroup $I_{m, e} := \langle m, m+1, \dots, m+e-1 \rangle$ is a numerical semigroup with $m(I_{m, e}) = m$ and $e(I_{m, e}) = e$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Minimal generators are pairwise incongruent modulo $m = m(S)$: if $g_1 < g_2$ were minimal generators with $g_1 \equiv g_2 \pmod m$, then $g_2 = g_1 + k m$ for some $k \ge 1$, contradicting minimality of $g_2$.
Hence $e(S) \le m(S)$.
Clearly $c(S) = 0 \iff 1 \in S \iff m(S) = 1 \iff \MinGen(S) = \{1\} \iff e(S) = 1$.

(2) If $c = 0$, the claim is trivial.
If $c > 0$, then since $0 \in S$ and $m \in S$, every multiple $q m$ with $0 \le q m < c$ belongs to $S \cap [0, c)$.
Hence the map $y \mapsto (m \lfloor y / m \rfloor,\, y \bmod m)$ injects $\{0, 1, \dots, c - 1\}$ into $(S \cap [0, c)) \times \{0, 1, \dots, m - 1\}$, giving $c \le m\, n$.
When $m(S) = e(S)$, this gives $c(S) \le e(S)\, n(S)$.

(3) If $e(S) = 2$, write $\MinGen(S) = \{a, b\}$ with $2 \le a < b$ and $\gcd(a, b) = 1$.
By Sylvester's classical theorem, $c(S) = (a-1)(b-1)$, and for every $x \in [0, c(S))$ exactly one of $x$ and $c(S) - 1 - x$ belongs to $S$: indeed $c(S) - 1 = ab - a - b \notin S$, so both cannot lie in $S$; conversely, writing $x = u a + v b$ with $u \in \Z$ and $0 \le v \le a - 1$, if $x \notin S$ then $u \le -1$, so $c(S) - 1 - x = (-1 - u)a + (a - 1 - v)b \in S$.
Hence $x \mapsto c(S) - 1 - x$ bijects $S \cap [0, c(S))$ with $[0, c(S)) \setminus S$, giving $2n(S) = c(S)$.

(4) Since $e \ge 2$, both $m$ and $m + 1$ lie in $I_{m, e}$.
For any $x \ge m^2$, writing $r = x \bmod m \in \{0, \dots, m-1\}$ gives $r(m+1) \le (m-1)(m+1) < m^2 \le x$ and $m \mid (x - r(m+1))$, so $x = k m + r(m+1) \in I_{m, e}$ with $k \ge 0$; thus $I_{m, e}$ is cofinite.
Every nonzero element of $I_{m, e}$ is at least $m$, and every sum of two nonzero elements is at least $2m > m + e - 1$ (since $e \le m$), so $\MinGen(I_{m, e}) = \{m, m+1, \dots, m+e-1\}$, giving $m(I_{m, e}) = m$ and $e(I_{m, e}) = e$.
\end{proof}

\subsection{The Ap{\'e}ry set and Selmer's identity}

For $0 \le r < m$, the $r$-th \emph{Ap{\'e}ry element} of $S$ modulo $m = m(S)$ is
\[
a_r := \min\{x \in S : x \equiv r \pmod m\},
\]
and the \emph{Ap{\'e}ry set} is $\Ap(S, m) = \{a_0, a_1, \dots, a_{m-1}\}$, with $a_0 = 0$.
Let $\beta = \beta(S) := \max_{0 \le r < m} a_r$.
By definition, $x \in S$ if and only if $x \ge a_{x \bmod m}$.

\begin{lemma}[Maximum Ap{\'e}ry element and Selmer's identity~\cite{selmer1977}]
\label{lem:apery-selmer}
For any numerical semigroup $S$ with $m = m(S)$, $c = c(S)$, $n = n(S)$, and $\beta = \max_{0 \le r < m} a_r$:
\begin{enumerate}
\item If $c > 0$, then $\beta = c + m - 1$.
\item Always
\begin{equation}
\label{eq:selmer}
2 \sum_{r = 0}^{m - 1} a_r = 2 m (c - n) + m(m - 1).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $c - 1 \notin S$, we have $c - 1 < a_{(c-1) \bmod m}$, and since $a_{(c-1) \bmod m} \equiv c - 1 \pmod m$ we must have $a_{(c-1) \bmod m} \ge c - 1 + m = c + m - 1$.
Conversely, for every $r \in \{0, \dots, m-1\}$, the unique integer in $[c, c + m - 1]$ congruent to $r$ modulo $m$ belongs to $S$, so $a_r \le c + m - 1$.
Hence $\beta = c + m - 1$.

(2) In each residue class $r \in \{0, \dots, m-1\}$, the nonnegative integers outside $S$ are precisely $r + j m$ for $0 \le j < (a_r - r)/m$, whose count is $(a_r - r)/m$.
Summing over $r = 0, \dots, m-1$ gives the genus $|\N \setminus S| = c - n = \frac{1}{m}\sum_{r=0}^{m-1} (a_r - r)$, and multiplying by $2m$ yields~\eqref{eq:selmer}.
\end{proof}

\subsection{The lexicographically minimal Ap{\'e}ry downset and exact Wilf identities}

Now assume $e = e(S) = d + 1 \ge 2$ (so $d \ge 1$ and $c > 0$), and enumerate the non-multiplicity minimal generators as $g = (g_1, \dots, g_d)$ with $\{m, g_1, \dots, g_d\} = \MinGen(S)$ and $g_i > 0$.
For any $x = (x_1, \dots, x_d) \in \N^d$ and any real weight vector $u = (u_1, \dots, u_d) \in \R^d$, write $w_u(x) := \sum_{i=1}^d u_i x_i$; in particular, $w_g(x) = \sum_{i=1}^d g_i x_i \in S$ for the generator tuple $g = (g_1, \dots, g_d)$.

A finite subset $B \subseteq \N^d$ is a \emph{downset} (order ideal) if $0 \in B$ and whenever $x \in B$ and $y \in \N^d$ satisfies $y_i \le x_i$ for all $i \in \{1, \dots, d\}$, we have $y \in B$.
For a downset $B \subseteq \N^d$, coordinate $i \in \{1, \dots, d\}$, and $x \in B$, write $x|_{i \leftarrow t}$ for the vector obtained from $x$ by replacing its $i$-th coordinate with $t$, and define the \emph{$i$-fiber ceiling}
\[
L_i(x) := \max\{t \in \N : x|_{i \leftarrow t} \in B\}.
\]
For any real weights $g \in \R^d$ and any real parameter $\beta \in \R$, define the \emph{unnormalized fiber-endpoint defect}
\begin{equation}
\label{eq:unnorm-defect}
H(B, g, \beta) := \sum_{i=1}^d \sum_{x \in B} \bigl(\beta - w_g(x|_{i \leftarrow L_i(x)})\bigr).
\end{equation}
Whenever $w_g(x) \le \beta$ for all $x \in B$, every summand $\beta - w_g(x|_{i \leftarrow L_i(x)})$ is nonnegative because $x|_{i \leftarrow L_i(x)} \in B$, and in particular $H(B, g, \beta) \ge 0$.

For our numerical semigroup $S$, every Ap{\'e}ry element $a_r$ has a representation $a_r = w_g(x)$ with $x \in \N^d$ (any $m$-term in a minimal-generator representation of $a_r$ would produce a strictly smaller element of $S$ in the same residue class modulo $m$).
Let $x^{(r)} \in \N^d$ be the \emph{lexicographically smallest} vector satisfying $w_g(x^{(r)}) = a_r$, and set
\begin{equation}
\label{eq:apery-downset}
B = B(S, g) := \{x^{(0)}, x^{(1)}, \dots, x^{(m-1)}\} \subseteq \N^d.
\end{equation}

\begin{lemma}[Properties of $B(S, g)$ and the fiber-reflection identity]
\label{lem:downset-identities}
Let $S$ be a numerical semigroup with $e = d + 1 \ge 2$, $m = m(S)$, $c = c(S) > 0$, $n = n(S)$, $\beta = \beta(S) = c + m - 1$, and non-multiplicity minimal generators $g = (g_1, \dots, g_d)$.
Let $B = B(S, g)$ be defined by~\eqref{eq:apery-downset}, let $H := H(B, g, \beta)$, and let $\eta := H / (m\beta) \ge 0$.
Then:
\begin{enumerate}
\item $B$ is a downset of cardinality $|B| = m$ containing every standard basis vector $e_i$ ($1 \le i \le d$), $w_g(x) \le \beta$ for all $x \in B$, and the residue map $x \mapsto w_g(x) \bmod m$ is injective on $B$.
\item For any finite downset $B' \subseteq \N^d$, any $g' \in \R^d$, and any $\beta' \in \R$,
\begin{equation}
\label{eq:fiber-reflection}
H(B', g', \beta') = d\, |B'|\, \beta' - (d + 1) \sum_{x \in B'} w_{g'}(x).
\end{equation}
\item In particular, for $B = B(S, g)$,
\begin{equation}
\label{eq:wilf-identities}
e\, n - c = \beta\, \eta - \frac{(e - 2)(m - 1)}{2}
\qquad \text{and} \qquad
n = \frac{\beta(1 + \eta)}{e} - \frac{m - 1}{2}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $w_g(x^{(r)}) = a_r$ are pairwise incongruent modulo $m$, the vectors $x^{(r)}$ are distinct, so $|B| = m$, $w_g(x) \le \beta$ on $B$, and $x \mapsto w_g(x) \bmod m$ is injective on $B$.
To check downward closure, suppose $x = x^{(r)} \in B$ and $y \le x$ coordinatewise.
First, $w_g(y) \in \Ap(S, m)$: if $w_g(y) = m + s$ for some $s \in S$, then $w_g(x) = m + (s + w_g(x - y))$ with $s + w_g(x - y) \in S$, contradicting $w_g(x) = a_r$.
Second, $y$ is lexicographically minimal for $w_g(y)$: if $y' <_{\mathrm{lex}} y$ satisfied $w_g(y') = w_g(y)$, then $y' + (x - y) <_{\mathrm{lex}} x$ would satisfy $w_g(y' + (x - y)) = w_g(x) = a_r$, contradicting minimality of $x$.
Thus $y \in B$.
Finally, each minimal generator $g_i$ lies in $\Ap(S, m)$ (as $g_i - m \notin S$ by minimality) and has the unique representation $e_i$ in $\{g_1, \dots, g_d\}$ (again by minimality), so $e_i \in B$.

(2) Partition $B'$ into $i$-fibers $F = \{x|_{i \leftarrow t} : 0 \le t \le L\}$ for each base point $x$ with $x_i = 0$ and ceiling $L = L_i(x)$.
On $F$, reflection $t \mapsto L - t$ gives $\sum_{t=0}^L t = \frac{1}{2} L(L+1)$, so $\sum_{y \in F} L_i(y) = (L+1)L = 2\sum_{y \in F} y_i$.
Summing over all $i$-fibers gives $\sum_{y \in B'} L_i(y) = 2\sum_{y \in B'} y_i$.
Since $w_{g'}(y|_{i \leftarrow L_i(y)}) = w_{g'}(y) + g'_i(L_i(y) - y_i)$, summing over $y \in B'$ gives
\begin{equation}
\label{eq:single-coord-slack}
\sum_{y \in B'} \bigl(\beta' - w_{g'}(y|_{i \leftarrow L_i(y)})\bigr)
= |B'|\,\beta' - \sum_{y \in B'} w_{g'}(y) - g'_i \sum_{y \in B'} y_i.
\end{equation}
Summing~\eqref{eq:single-coord-slack} over $i = 1, \dots, d$ and using $\sum_{i=1}^d g'_i y_i = w_{g'}(y)$ yields~\eqref{eq:fiber-reflection}.

(3) Applying~\eqref{eq:fiber-reflection} to $B = B(S, g)$ with $|B| = m$, $d = e - 1$, and $\sum_{x \in B} w_g(x) = \sum_{r=0}^{m-1} a_r$ gives
\[
m \beta \eta = H = (e - 1) m \beta - e \sum_{r=0}^{m-1} a_r.
\]
Substituting Selmer's identity~\eqref{eq:selmer}, namely $\sum_{r=0}^{m-1} a_r = m(c - n) + \frac{1}{2} m(m - 1)$, dividing by $m > 0$, and using $\beta = c + m - 1$ yields
\[
\beta \eta = (e - 1)(c + m - 1) - e(c - n) - \frac{e(m - 1)}{2}
= e n - c + \frac{(e - 2)(m - 1)}{2},
\]
which rearranges to both identities in~\eqref{eq:wilf-identities}.
\end{proof}

Notice that dropping the nonnegative term $\beta \eta$ from~\eqref{eq:wilf-identities} yields $n/c \ge 1/e - (m - 1)/(2c)$ (since $\beta \ge c$); combined with Lemma~\ref{lem:conductor-factorization} and $c \ge m$, which force $m/c \to 0$ as $c \to \infty$ (or $m \to \infty$) at fixed $e$, this recovers Zhai's asymptotic estimate $n/c \ge 1/e - o(1)$.
Improving $1/e - o(1)$ to a strict gap $1/e + b_e$ therefore reduces to proving a uniform positive lower bound $\eta \ge \delta_{e-1} > 0$ independent of $m$ and $c$ whenever $m > e \ge 3$.

\section{Finite Downset Deficit, Simplex Obstruction, and Quadratic Conductor Threshold}
\label{sec:finite-deficit}

For integers $d \ge 1$ and $h \ge 0$, denote the discrete $d$-simplex of height $h$ by
\[
P_h = P_{d, h} := \left\{x \in \N^d : \sum_{i=1}^d x_i \le h\right\},
\qquad |P_h| = \binom{h + d}{d}.
\]
Notice that $|P_0| = 1$ and $|P_1| = d + 1$.
This section proves two finite combinatorial lemmas---Lemma~\ref{lem:defect-half-beta} giving $H \ge \beta/2$ for every non-simplex downset containing the coordinate unit vectors, and Lemma~\ref{lem:simplex-no-sdr} giving a general abelian-group obstruction against injective homomorphisms on a discrete simplex $P_h$ ($d, h \ge 2$)---then deduces in Corollary~\ref{cor:eta-1-over-2m} that $B(S, g) \neq P_h$ and $\eta(S) \ge 1/(2m)$ whenever $m > e \ge 3$, which yields Theorem~\ref{thm:quadratic-conductor}.

\begin{lemma}[Finite weighted-downset endpoint-defect bound]
\label{lem:defect-half-beta}
Let $d \ge 1$, let $B \subseteq \N^d$ be a finite downset containing every unit vector $e_1, \dots, e_d$, let $g \in \R_{>0}^d$, and let $\beta \in \R$ satisfy $w_g(x) \le \beta$ for all $x \in B$.
If $B \neq P_h$ for every $h \in \N$, then
\[
H(B, g, \beta) \ge \frac{\beta}{2}.
\]
\end{lemma}

\begin{proof}
Since $e_i \in B$, we have $0 < g_i = w_g(e_i) \le \beta$ for all $i$.
Let $\mathrm{Below} := \{z \in \N^d : w_g(z) \le \beta\}$, which is finite because $\min_i g_i > 0$.
We split into two cases according to whether $B$ is a proper subset of $\mathrm{Below}$.

\emph{Case 1: $B \subsetneq \mathrm{Below}$.}
(This minimal-hole argument also occurs in~\cite{yu2026second} and yields the stronger bound $H \ge \beta$.)
Pick $z^{(0)} \in \mathrm{Below} \setminus B$ minimizing $\sum_{i=1}^d z^{(0)}_i$.
Since $0 \in B$, we have $\sum_{i=1}^d z^{(0)}_i \ge 1$.
For each $i$ with $z^{(0)}_i \ge 1$, let $y := z^{(0)} - e_i$.
Then $w_g(y) = w_g(z^{(0)}) - g_i < \beta$ and $\sum_j y_j < \sum_j z^{(0)}_j$, so $y \in B$ by minimality of $z^{(0)}$.
Since $y|_{i \leftarrow z^{(0)}_i} = z^{(0)} \notin B$, the $i$-fiber of $y$ has ceiling $L_i(y) = z^{(0)}_i - 1$ and consists of the $z^{(0)}_i$ points $F_i := \{z^{(0)}|_{i \leftarrow t} : 0 \le t \le z^{(0)}_i - 1\} \subseteq B$.
Every $x \in F_i$ has fiber endpoint $y$, so its $i$-slack equals $\beta - w_g(y) = \beta - w_g(z^{(0)}) + g_i$.
Because all fiber slacks are nonnegative, the total $i$-coordinate contribution to $H$ is at least $z^{(0)}_i(\beta - w_g(z^{(0)}) + g_i)$ (which also holds trivially when $z^{(0)}_i = 0$).
Summing over $i = 1, \dots, d$ yields
\begin{align*}
H &\ge \sum_{i=1}^d z^{(0)}_i \bigl(\beta - w_g(z^{(0)}) + g_i\bigr)
= \left(\sum_{i=1}^d z^{(0)}_i\right)\bigl(\beta - w_g(z^{(0)})\bigr) + w_g(z^{(0)}) \\
&\ge 1 \cdot \bigl(\beta - w_g(z^{(0)})\bigr) + w_g(z^{(0)}) = \beta \ge \frac{\beta}{2}.
\end{align*}

\emph{Case 2: $B = \mathrm{Below}$.}
For each $i \in \{1, \dots, d\}$, set $h_i := \lfloor \beta / g_i \rfloor \ge 1$, so $h_i g_i \le \beta < (h_i + 1) g_i$.
Let $h := \min_i h_i \ge 1$, attained at some coordinate $i_G$.

If $h_i = h$ for every $i$, then $\beta/(h+1) < g_i \le \beta/h$ for all $i$.
Hence $\sum_i x_i \le h$ implies $w_g(x) \le (\beta/h) \sum_i x_i \le \beta$ (so $x \in B$), whereas $\sum_i x_i \ge h + 1$ implies $w_g(x) > (\beta/(h+1)) \sum_i x_i \ge \beta$ (so $x \notin B$).
Thus $B = P_h$, contradicting the hypothesis.

Therefore there exists a coordinate $i_a \neq i_G$ with $h_{i_a} \ge h + 1$.
Write $G := g_{i_G}$ and $a := g_{i_a}$, so
\[
(h + 1)a \le \beta, \qquad h G \le \beta < (h + 1)G, \qquad \text{and hence } 0 < a < G.
\]
We lower-bound $H$ by the $i_G$-coordinate slack alone, summed over $h + 1$ pairwise disjoint $i_G$-fibers lying in the $(i_a, i_G)$-plane.
For integers $u, t \ge 0$, write $p(u, t) := u e_{i_a} + t e_{i_G}$, which has weight $w_g(p(u, t)) = ua + tG$.
First, the axis fiber $F_{\mathrm{axis}} := \{p(0, t) : 0 \le t \le h\} \subseteq B$ has ceiling $L_{i_G} = h$ and contributes
\[
\sum_{x \in F_{\mathrm{axis}}} \bigl(\beta - w_g(x|_{i_G \leftarrow L_{i_G}(x)})\bigr) = (h + 1)(\beta - h G).
\]
Next, for each $k \in \{0, 1, \dots, h - 1\}$, define the integer
\[
s_k := \left\lfloor \frac{\beta - (k + 1)G}{a} \right\rfloor + 1 \ge 1.
\]
By definition of floor,
\begin{equation}
\label{eq:sk-bounds}
(k + 1)G - a \le \beta - s_k a < (k + 1)G.
\end{equation}
Since $a < G$, the intervals $[(k+1)G - a, (k+1)G)$ for $k = 0, \dots, h - 1$ are pairwise disjoint, so the integers $s_0, \dots, s_{h-1} \ge 1$ are pairwise distinct.
For each $k < h$,~\eqref{eq:sk-bounds} gives $s_k a + k G \le \beta - (G - a) < \beta < s_k a + (k + 1)G$.
Consequently, $F_k := \{p(s_k, t) : 0 \le t \le k\}$ is an $i_G$-fiber of $B$ with ceiling $L_{i_G} = k$, and each of its $k + 1$ points has $i_G$-slack
\[
\beta - (s_k a + k G) \ge G - a.
\]
Since $F_{\mathrm{axis}}, F_0, \dots, F_{h-1}$ are pairwise disjoint subsets of $B$ and $\sum_{k=0}^{h-1}(k + 1) = h(h+1)/2$, we obtain
\begin{align*}
H &\ge (h + 1)(\beta - h G) + \frac{h(h + 1)}{2}(G - a) \\
  &= (h + 1)\beta - \frac{h(h + 1)}{2}(a + G) \\
  &= (h + 1)\beta - \frac{h}{2}\bigl((h + 1)a\bigr) - \frac{h + 1}{2}(h G) \\
  &\ge (h + 1)\beta - \frac{h}{2}\beta - \frac{h + 1}{2}\beta = \frac{\beta}{2},
\end{align*}
using $(h + 1)a \le \beta$ and $h G \le \beta$ in the last inequality.
\end{proof}

\begin{remark}[Sharpness of Lemma~\ref{lem:defect-half-beta}]
\label{rem:lemma1-sharp}
The constant $1/2$ in Lemma~\ref{lem:defect-half-beta} is sharp.
For $d = 2$, $g = (1, 2)$, and $\beta = 2$, the full sublevel set is $B = \{(0,0), (1,0), (2,0), (0,1)\} \neq P_h$, which has $L_1 = (2, 2, 2, 0)$ and $L_2 = (1, 0, 0, 1)$, giving endpoint slacks $(0, 0, 0, 0)$ along coordinate~$1$ and $(0, 1, 0, 0)$ along coordinate~$2$, hence $H = 1 = \beta/2$.
\end{remark}

\begin{lemma}[Discrete simplex residue obstruction]
\label{lem:simplex-no-sdr}
Let $d \ge 2$ and $h \ge 2$.
For every finite abelian group $G$ of order $|G| = |P_h| = \binom{h + d}{d}$ and every group homomorphism $\varphi \colon \Z^d \to G$, the restriction of $\varphi$ to $P_h \subseteq \N^d \subseteq \Z^d$ is not injective.
\end{lemma}

\begin{proof}
(This signed-difference counting obstruction also occurs in~\cite{yu2026second}, and a sign-flipped variant appears in~\cite[Lemma~4.1]{svoray2026}.)
For $z \in \Z^d$, write $z^+, z^- \in \N^d$ for its positive and negative parts, so $z = z^+ - z^-$.
Consider the finite signed test set
\[
D := \left\{ z \in \Z^d : \sum_{i=1}^d z^+_i \le h - 1 \text{ and } \sum_{i=1}^d z^-_i \le 1 \right\}.
\]
Clearly $D$ contains the disjoint union of $P_{h-1} \subseteq \N^d$ (where $z^- = 0$) and the image of the injective map
\[
\Sigma_A := \bigl\{(i, x) \in \{1, \dots, d\} \times P_{h-1} : x_i = 0\bigr\} \longrightarrow D,
\qquad (i, x) \longmapsto x - e_i.
\]
For each $i \in \{1, \dots, d\}$, the slice $\{x \in P_{h-1} : x_i = 0\}$ is in bijection with the $(d-1)$-dimensional simplex $P_{d-1, h-1}$ of cardinality $\binom{h + d - 2}{d - 1}$, so $|\Sigma_A| = d\binom{h + d - 2}{d - 1}$.
On the other hand, $P_h = P_{h-1} \sqcup F_h$, where the top face $F_h = \{x \in \N^d : \sum_i x_i = h\}$ has cardinality $\binom{h + d - 1}{d - 1}$.
Because $d \ge 2$ and $h \ge 2$, we have $(d - 1)(h - 1) \ge 1$, so $d h > h + d - 1$ and therefore
\[
|\Sigma_A| = d \binom{h + d - 2}{d - 1}
= \frac{d h}{h + d - 1} \binom{h + d - 1}{d - 1} > |F_h|.
\]
Consequently $|D| \ge |P_{h-1}| + |\Sigma_A| > |P_{h-1}| + |F_h| = |P_h| = |G|$.
By the pigeonhole principle, there exist distinct $z_1, z_2 \in D$ with $\varphi(z_1) = \varphi(z_2)$.
Set $u := (z_1 - z_2)^+ \in \N^d$ and $v := (z_1 - z_2)^- \in \N^d$.
Then $u - v = z_1 - z_2 \neq 0$, so $u \neq v$, while $\varphi(u) - \varphi(v) = \varphi(z_1 - z_2) = 0$, i.e.\ $\varphi(u) = \varphi(v)$.
Moreover, for every coordinate $i$, $(z_{1,i} - z_{2,i})^+ \le z^+_{1,i} + z^-_{2,i}$ and $(z_{1,i} - z_{2,i})^- \le z^-_{1,i} + z^+_{2,i}$, so
\[
\sum_{i=1}^d u_i \le \sum_{i=1}^d z^+_{1,i} + \sum_{i=1}^d z^-_{2,i} \le (h - 1) + 1 = h,
\qquad
\sum_{i=1}^d v_i \le \sum_{i=1}^d z^-_{1,i} + \sum_{i=1}^d z^+_{2,i} \le 1 + (h - 1) = h.
\]
Thus $u, v \in P_h$ are distinct elements with $\varphi(u) = \varphi(v)$, proving that $\varphi|_{P_h}$ is not injective.
\end{proof}

Combining Lemmas~\ref{lem:downset-identities}, \ref{lem:defect-half-beta}, and~\ref{lem:simplex-no-sdr} yields the finite-multiplicity deficit lower bound and Theorem~\ref{thm:quadratic-conductor}.

\begin{corollary}[Finite-multiplicity relative deficit]
\label{cor:eta-1-over-2m}
Let $S$ be a numerical semigroup with $e = d + 1 \ge 3$ ($d \ge 2$) and $m = m(S) > e$.
Then the lexicographic Ap{\'e}ry downset $B = B(S, g)$ satisfies $B \neq P_h$ for every $h \in \N$, and its normalized defect satisfies
\[
\eta(S) = \frac{H(B, g, \beta)}{m \beta} \ge \frac{1}{2m}.
\]
\end{corollary}

\begin{proof}
Suppose $B = P_h$ for some $h \in \N$.
Then $\binom{h + d}{d} = |P_h| = |B| = m > d + 1$.
Since $|P_0| = 1$ and $|P_1| = d + 1$, we must have $h \ge 2$.
Applying Lemma~\ref{lem:simplex-no-sdr} to $G = \Z/m\Z$ and $\varphi(z) = \sum_{i=1}^d g_i z_i \bmod m$ contradicts the residue injectivity of $B$ in Lemma~\ref{lem:downset-identities}(1).
Thus $B \neq P_h$ for all $h \in \N$.
By Lemma~\ref{lem:defect-half-beta} and Lemma~\ref{lem:downset-identities}(1), $H(B, g, \beta) \ge \beta/2$, and dividing by $m \beta > 0$ gives $\eta(S) \ge 1/(2m)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quadratic-conductor}]
Since $e \le m$, either $m = e$ or $m > e$.
If $m = e$, then $c \le e n$ by Proposition~\ref{prop:boundary-cases}(2).
If $m > e$, then $c > 0$, $\beta = c + m - 1$, and by Lemma~\ref{lem:downset-identities}(3) and Corollary~\ref{cor:eta-1-over-2m},
\[
e n - c = \beta \eta - \frac{(e - 2)(m - 1)}{2}
\ge \frac{\beta}{2m} - \frac{(e - 2)(m - 1)}{2}
= \frac{(c + m - 1) - m(e - 2)(m - 1)}{2m} \ge 0.
\qedhere
\]
\end{proof}

\begin{remark}
\label{rem:quad-example}
Theorem~\ref{thm:quadratic-conductor} gives an explicit quadratic conductor threshold for any fixed $(m, e)$ with $m > e \ge 3$ directly from Lemmas~\ref{lem:defect-half-beta} and~\ref{lem:simplex-no-sdr}; for instance, at $(m, e) = (25, 5)$ (the first multiplicity beyond the $m \le 24$ fixed-multiplicity range cited in~\cite{collier2026}), Wilf's inequality holds whenever $c(S) \ge 25 \cdot 3 \cdot 24 - 24 = 1776$.
Whereas Yu~\cite{yu2026additive,yu2026second} bounds $H$ in terms of the second-smallest minimal generator $a$, Lemma~\ref{lem:defect-half-beta} bounds $H$ in terms of $\beta = c + m - 1$, yielding a conductor threshold independent of $a$.
\end{remark}

\section{Uniform Relative Deficit for \texorpdfstring{$m > e \ge 3$}{m > e >= 3}}
\label{sec:uniform-deficit}

We now remove the $1/m$ decay from Corollary~\ref{cor:eta-1-over-2m} and establish a uniform positive lower bound $\eta(S) \ge \delta_d$ depending only on $d = e - 1 \ge 2$.
Throughout this section, fix $d \ge 2$ and write $\gamma = \gamma_d$, $v = v_d$, $r = r_d$, $t = t_d$, $M_0 = M_0(d)$, and $\delta = \delta_d$ as defined in~\eqref{eq:constants-aux}--\eqref{eq:constants-main}.

Given a finite downset $B \subseteq \N^d$ of cardinality $|B| = m > 0$ and normalized positive real weights $\lambda \in \R_{>0}^d$ satisfying $w_\lambda(x) \le 1$ on $B$, define for each coordinate $i \in \{1, \dots, d\}$ and $x \in B$ the \emph{normalized capacity} and \emph{normalized fiber slack}:
\[
C_i(x) := 1 - \sum_{j \neq i} \lambda_j x_j = 1 - w_\lambda(x|_{i \leftarrow 0}),
\qquad
S_i(x) := 1 - w_\lambda(x|_{i \leftarrow L_i(x)}) = C_i(x) - \lambda_i L_i(x).
\]
Then $0 \le S_i(x) \le C_i(x) \le 1$, and the unnormalized defect at level $1$ is $H_1 := H(B, \lambda, 1) = \sum_{i=1}^d \sum_{x \in B} S_i(x)$.
When $\lambda_i = g_i / \beta$, scaling homogeneity gives $H_1 = H(B, g, \beta)/\beta = m\eta$, so $\eta = H_1 / m$.

\subsection{Sub-lemma 4.1: Coarse-coordinate elimination}

\begin{lemma}[Uniform upper bound on normalized mesh sizes]
\label{lem:all-mesh-small}
Let $d \ge 2$, let $B \subseteq \N^d$ be a finite downset of cardinality $|B| = m > M_0(d)$, and let $\lambda \in \R_{>0}^d$ satisfy $w_\lambda(x) \le 1$ for all $x \in B$.
If $H_1 / m < \delta_d$, then $\lambda_i < \gamma_d$ for every $i \in \{1, \dots, d\}$.
\end{lemma}

\begin{proof}
\emph{Step 1: At least one coordinate is tiny ($\exists j,\ \lambda_j \le r$).}
Suppose for contradiction that $\lambda_l > r$ for every $l \in \{1, \dots, d\}$.
For every $x \in B$ and every $l$, $\lambda_l x_l \le w_\lambda(x) \le 1$, so $x_l \le \lfloor 1/\lambda_l \rfloor$.
Thus $B$ embeds into $\prod_{l=1}^d \{0, 1, \dots, \lfloor 1/\lambda_l \rfloor\}$, giving
\[
m = |B| \le \prod_{l=1}^d \left(\left\lfloor \frac{1}{\lambda_l} \right\rfloor + 1\right)
\le \left(1 + \frac{1}{r}\right)^d = M_0,
\]
contradicting $m > M_0$.
Hence there exists $j \in \{1, \dots, d\}$ with $a := \lambda_j \le r$.

\emph{Step 2: Suppose some coordinate $i$ has $b := \lambda_i \ge \gamma$.}
Since $r = v\gamma/32 < \gamma$, we have $i \neq j$.
By~\eqref{eq:single-coord-slack} and~\eqref{eq:fiber-reflection} at level $1$,
\[
\sum_{x \in B} S_j(x) = m - \sum_{x \in B} w_\lambda(x) - a \sum_{x \in B} x_j
\qquad\text{and}\qquad
0 \le H_1 = d m - (d + 1) \sum_{x \in B} w_\lambda(x).
\]
From the second relation $\sum_{x \in B} w_\lambda(x) \le \frac{d}{d+1} m$, so $m - \sum_{x \in B} w_\lambda(x) \ge \frac{1}{d+1} m = 4 v m$.
Meanwhile, $\sum_{x \in B} S_j(x) \le H_1 < m\delta \le v m$.
Combining these gives $a \sum_{x \in B} x_j \ge 3 v m$, and by fiber reflection $\sum_{x \in B} L_j(x) = 2\sum_{x \in B} x_j$, so
\[
\sum_{x \in B} a L_j(x) \ge 6 v m.
\]
Define the wide subset $B_{\mathrm{wide}} := \{x \in B : a L_j(x) \ge 2 v\}$.
Since $a L_j(x) \le w_\lambda(x|_{j \leftarrow L_j(x)}) \le 1$ on $B$ and $a L_j(x) < 2 v$ on $B \setminus B_{\mathrm{wide}}$, we get
\[
6 v m \le \sum_{x \in B} a L_j(x) \le |B_{\mathrm{wide}}| + 2 v m,
\qquad \text{hence } |B_{\mathrm{wide}}| \ge 4 v m.
\]

\emph{Step 3: At least half of every wide $j$-fiber has $i$-slack at least $r$.}
Because $L_j(x)$ depends only on $x|_{j \leftarrow 0}$, $B_{\mathrm{wide}}$ is a disjoint union of complete $j$-fibers $\mathrm{Fib}(x^{(0)}) = \{x^{(0)}|_{j \leftarrow k} : 0 \le k \le L\}$, where $x^{(0)} \in B$ satisfies $x^{(0)}_j = 0$ and $L = L_j(x^{(0)})$ satisfies $a L \ge 2 v$.
Fix one such base $x^{(0)}$ and write $x^{(k)} := x^{(0)}|_{j \leftarrow k}$ for $0 \le k \le L$.
Since $i \neq j$, the $i$-capacity decreases linearly along the fiber:
\[
C_i(x^{(k)}) = C_i(x^{(0)}) - a k.
\]
Moreover, setting $Q_{\max} := 128\,d(d+1) = 1/\gamma$, we have for every $k \le L$ that $\gamma L_i(x^{(k)}) \le b L_i(x^{(k)}) \le w_\lambda(x^{(k)}|_{i \leftarrow L_i(x^{(k)})}) \le 1$, so $L_i(x^{(k)}) \in \{0, 1, \dots, Q_{\max}\}$.

Partition the small-slack indices $\mathrm{Bad} := \{k \in \{0, \dots, L\} : S_i(x^{(k)}) < r\}$ by the value $q = L_i(x^{(k)})$ into $\mathrm{Bad}_q := \{k \in \mathrm{Bad} : L_i(x^{(k)}) = q\}$.
If $\mathrm{Bad}_q$ is nonempty, let $k_{\min} = \min \mathrm{Bad}_q$.
For any $k \in \mathrm{Bad}_q$, we have $k \ge k_{\min}$ and
\[
0 \le S_i(x^{(k)}) = C_i(x^{(0)}) - a k - b q = S_i(x^{(k_{\min})}) - a(k - k_{\min}) < r - a(k - k_{\min}),
\]
so $k - k_{\min} \le \lfloor r/a \rfloor$.
Therefore $|\mathrm{Bad}_q| \le \lfloor r/a \rfloor + 1 \le 2 r / a$ (using $a \le r$).
Summing over $q = 0, \dots, Q_{\max}$ and using $Q_{\max} + 1 \le 2 Q_{\max} = 2/\gamma$, $r = v\gamma/32$, and $a L \ge 2 v$ gives
\[
|\mathrm{Bad}| \le (Q_{\max} + 1) \frac{2 r}{a} \le \frac{4 r}{\gamma a} = \frac{v}{8 a} \le \frac{L}{16} < \frac{L + 1}{2}.
\]
Thus at least $(L + 1)/2$ elements $y \in \mathrm{Fib}(x^{(0)})$ satisfy $S_i(y) \ge r$, so
\[
\sum_{y \in \mathrm{Fib}(x^{(0)})} S_i(y) \ge \frac{r}{2} |\mathrm{Fib}(x^{(0)})|.
\]
Summing over all disjoint fibers composing $B_{\mathrm{wide}}$ yields
\[
H_1 \ge \sum_{y \in B} S_i(y) \ge \sum_{y \in B_{\mathrm{wide}}} S_i(y) \ge \frac{r}{2} |B_{\mathrm{wide}}| \ge 2 v r m \ge m \delta > H_1,
\]
a contradiction.
Hence $\lambda_i < \gamma$ for every $i$.
\end{proof}

\subsection{Sub-lemma 4.2: Two-sweep discrete conditional coordinate refresh}

The key geometric step shows that when every mesh size $\lambda_i$ is smaller than $\gamma_d$ and $\eta < \delta_d$, the downset $B$ contains every lattice point in the scaled simplex $\{w_\lambda(y) \le t_d\}$.
To avoid measure-theoretic machinery and keep the proof completely finitary (matching the Lean formalization directly), we model a two-sweep Gibbs sampler on $B$ over a finite uniform clock space whose size is divisible by every fiber cardinality $L_i(x) + 1 \le m$.

\begin{lemma}[Inner scaled simplex containment]
\label{lem:mesh-simplex-in-B}
Let $d \ge 2$, let $B \subseteq \N^d$ be a finite downset of cardinality $|B| = m > 0$, and let $\lambda \in \R_{>0}^d$ satisfy $\lambda_i < \gamma_d$ for all $i$ and $w_\lambda(x) \le 1$ for all $x \in B$.
If $H_1 / m < \delta_d$, then every $y \in \N^d$ with $w_\lambda(y) \le t_d$ belongs to $B$.
\end{lemma}

\begin{proof}
Fix $y \in \N^d$ with $w_\lambda(y) \le t$, and set $z_i := \lambda_i y_i \ge 0$, so $\sum_{i=1}^d z_i \le t$.
Define the finite clock parameters
\[
M := m!, \qquad Q := 1024\, d^2 (d + 1), \qquad N_u := Q M,
\]
and the request quotas
\[
K_1 := 4 d M = N_u \frac{\gamma}{2}, \qquad K_2 := 8 d M = N_u \gamma.
\]
For every $x \in B$ and every coordinate $i \in \{1, \dots, d\}$, the $i$-fiber of $x$ has size $L_i(x) + 1 \le |B| = m$, so $(L_i(x) + 1) \mid M \mid N_u$; write $D_i(x) := N_u / (L_i(x) + 1) \in \N_{>0}$.

\emph{Step 1: Single-step refresh, exact uniformity, and rounding.}
For $i \in \{1, \dots, d\}$, $x \in B$, and $u \in \{0, \dots, N_u - 1\}$, define the deterministic coordinate refresh
\[
R_i(x, u) := x|_{i \leftarrow \lfloor u / D_i(x) \rfloor} \in B.
\]
Define $\Phi_i \colon B \times \{0, \dots, N_u - 1\} \to B \times \{0, \dots, N_u - 1\}$ by
\[
\Phi_i(x, u) := \bigl(R_i(x, u),\ x_i D_i(x) + (u \bmod D_i(x))\bigr).
\]
Since $D_i(R_i(x, u)) = D_i(x)$ (both points lie in the same $i$-fiber), $0 \le x_i \le L_i(x)$, and $0 \le u \bmod D_i(x) < D_i(x)$, the map $\Phi_i$ preserves $B \times \{0, \dots, N_u - 1\}$ and is an involution: $\Phi_i(\Phi_i(x, u)) = (x, u)$.
Therefore, for any function $f \colon B \to \R$,
\begin{equation}
\label{eq:refresh-uniform}
\sum_{x \in B} \sum_{u = 0}^{N_u - 1} f(R_i(x, u)) = N_u \sum_{x \in B} f(x).
\end{equation}
Furthermore, writing $U := u / N_u \in [0, 1)$ and $x' := R_i(x, u)$, we have $u / D_i(x) = U(L_i(x) + 1)$, hence $U(L_i(x) + 1) - 1 < x'_i \le U(L_i(x) + 1)$.
Multiplying by $\lambda_i$ and substituting $\lambda_i L_i(x) = C_i(x) - S_i(x)$ yields the rounding inequalities
\begin{equation}
\label{eq:refresh-rounding}
U C_i(x) - \lambda_i - S_i(x) \le \lambda_i x'_i \le U\bigl(C_i(x) - S_i(x) + \lambda_i\bigr) \le U C_i(x) + \lambda_i.
\end{equation}

\emph{Step 2: Two-sweep trajectories.}
Consider the finite trajectory space $\Omega := B \times \{0, \dots, N_u - 1\}^{2d}$, of cardinality $m N_u^{2d}$.
For $(x_0, u) \in \Omega$ with $u = (u_0, \dots, u_{2d-1})$, define $X_0 = x_0$ and recursively, for $k = 0, \dots, 2d - 1$,
\[
X_{k+1} := R_{i(k)}(X_k, u_k),
\]
where $i(k) \in \{1, \dots, d\}$ denotes the coordinate $(k \bmod d) + 1$ (so steps $0, \dots, d-1$ form Sweep~1 across coordinates $1, \dots, d$, and steps $d, \dots, 2d-1$ form Sweep~2 across coordinates $1, \dots, d$).
By induction on $k$ using~\eqref{eq:refresh-uniform}, every marginal $X_k$ is exactly uniform on $B$: for every $f \colon B \to \R$ and $0 \le k \le 2d$,
\begin{equation}
\label{eq:traj-uniform}
\sum_{(x_0, u) \in \Omega} f(X_k(x_0, u)) = N_u^{2d} \sum_{x \in B} f(x).
\end{equation}

\emph{Step 3: Good request trajectories vs.\ bad second-sweep slacks.}
For each step $k \in \{0, \dots, 2d - 1\}$, state $x \in B$, and clock $w \in \{0, \dots, N_u - 1\}$, define the step-request predicate $\mathrm{Req}_k(x, w)$ as follows (with $i = i(k)$):
\begin{itemize}
\item If $k < d$ (Sweep~1): $w < K_1$.
\item If $k \ge d$ (Sweep~2) and $C_i(x) \ge z_i + 5\gamma$: $\frac{z_i + 2\gamma}{C_i(x)} \le \frac{w}{N_u} \le \frac{z_i + 3\gamma}{C_i(x)}$.
\item If $k \ge d$ (Sweep~2) and $C_i(x) < z_i + 5\gamma$: $w < K_2$.
\end{itemize}
For every $x \in B$, the number of $w \in \{0, \dots, N_u - 1\}$ satisfying $\mathrm{Req}_k(x, w)$ is at least $K_1$ when $k < d$, and at least $K_2$ when $k \ge d$: in the second case, the real interval $I = [\frac{z_i + 2\gamma}{C_i(x)} N_u, \frac{z_i + 3\gamma}{C_i(x)} N_u]$ lies inside $[0, N_u)$ (as $z_i + 3\gamma < z_i + 5\gamma \le C_i(x)$) and has length $\frac{\gamma}{C_i(x)} N_u \ge \gamma N_u = K_2$ (as $C_i(x) \le 1$), so $|I \cap \Z| \ge K_2$.
Let $\mathrm{GoodReq} := \{(x_0, u) \in \Omega : \forall k < 2d,\ \mathrm{Req}_k(X_k, u_k)\}$.
By induction on the prefix length, every starting state $x_0 \in B$ contributes at least $K_1^d K_2^d$ trajectories to $\mathrm{GoodReq}$, hence
\[
|\mathrm{GoodReq}| \ge m K_1^d K_2^d = m N_u^{2d} \left(\frac{\gamma^2}{2}\right)^d.
\]

Now define the bad second-sweep slack event
\[
\mathrm{BadSlack} := \bigcup_{r=0}^{d-1} \mathrm{Bad}_r, \qquad
\mathrm{Bad}_r := \bigl\{(x_0, u) \in \Omega : S_{r+1}(X_{d+r}) > \gamma\bigr\}.
\]
By Markov's inequality and exact uniformity~\eqref{eq:traj-uniform}, for each $r \in \{0, \dots, d-1\}$,
\[
\gamma\, |\mathrm{Bad}_r| \le \sum_{(x_0, u) \in \Omega} S_{r+1}(X_{d+r}) = N_u^{2d} \sum_{x \in B} S_{r+1}(x).
\]
Summing over $r = 0, \dots, d - 1$ and using $H_1 < m\delta \le m (\gamma/d) (\gamma^2/2)^d$ together with $d \ge 2$ gives
\[
\gamma\, |\mathrm{BadSlack}| \le \sum_{r=0}^{d-1} \gamma\, |\mathrm{Bad}_r|
\le N_u^{2d} H_1 < m N_u^{2d} \frac{\gamma}{d} \left(\frac{\gamma^2}{2}\right)^d
< \gamma m N_u^{2d} \left(\frac{\gamma^2}{2}\right)^d \le \gamma\, |\mathrm{GoodReq}|.
\]
Hence $|\mathrm{BadSlack}| < |\mathrm{GoodReq}|$, so there exists a winning trajectory $(x_0, u) \in \mathrm{GoodReq} \setminus \mathrm{BadSlack}$.

\emph{Step 4: Tracking the winning trajectory.}
Along this fixed trajectory $(x_0, u)$:
\begin{enumerate}
\item \emph{Sweep~1.} After step $k < d$ refreshes coordinate $i = k + 1$ with $U_k = u_k/N_u < K_1/N_u = \gamma/2$, the upper rounding bound~\eqref{eq:refresh-rounding} together with $C_i \le 1$, $S_i \ge 0$, and $\lambda_i < \gamma < 1$ gives
\[
\lambda_i X_{k+1, i} \le U_k(C_i - S_i + \lambda_i) < \frac{\gamma}{2}(1 + \gamma) < \gamma.
\]
Since subsequent Sweep~1 steps leave coordinate $i$ unchanged, at the end of Sweep~1 we have $\lambda_j X_{d, j} < \gamma$ for every $j \in \{1, \dots, d\}$.
\item \emph{Sweep~2.} Note first that
\[
5 d \gamma = \frac{5}{128(d+1)} \le \frac{1}{16 d} = 1 - t
\]
(equivalently $5 d \le 8(d+1)$, which holds for all $d \ge 0$).
We prove by induction on $r \in \{0, \dots, d\}$ that at state $X_{d+r}$:
\begin{itemize}
\item for every $j \le r$, $z_j \le \lambda_j X_{d+r, j} \le z_j + 5\gamma$;
\item for every $j > r$, $\lambda_j X_{d+r, j} < \gamma$.
\end{itemize}
The base case $r = 0$ is the Sweep~1 conclusion.
Assume the claim holds for $r < d$, and consider step $d + r$, which refreshes coordinate $i = r + 1$.
For every $j \neq i$, either $j \le r$ (so $\lambda_j X_{d+r, j} \le z_j + 5\gamma$) or $j > r + 1$ (so $\lambda_j X_{d+r, j} < \gamma \le z_j + 5\gamma$).
Hence
\begin{align*}
C_i(X_{d+r}) &= 1 - \sum_{j \neq i} \lambda_j X_{d+r, j}
\ge 1 - \sum_{j \neq i} (z_j + 5\gamma) \\
&= \left(1 - \sum_{j=1}^d z_j\right) + z_i - 5(d - 1)\gamma
\ge (1 - t) + z_i - 5(d - 1)\gamma
\ge z_i + 5\gamma.
\end{align*}
Therefore the active branch of $\mathrm{Req}_{d+r}$ fires, giving $U_{d+r} C_i(X_{d+r}) \in [z_i + 2\gamma, z_i + 3\gamma]$.
Since $(x_0, u) \notin \mathrm{BadSlack}$, we also have $S_i(X_{d+r}) \le \gamma$, while $\lambda_i < \gamma$.
By the rounding inequalities~\eqref{eq:refresh-rounding},
\begin{align*}
z_i &= (z_i + 2\gamma) - \gamma - \gamma \le U_{d+r} C_i(X_{d+r}) - \lambda_i - S_i(X_{d+r}) \\
&\le \lambda_i X_{d+r+1, i}
\le U_{d+r} C_i(X_{d+r}) + \lambda_i \le z_i + 4\gamma \le z_i + 5\gamma,
\end{align*}
and all coordinates $j \neq i$ are untouched, completing the induction.
\end{enumerate}

At $r = d$, the final state $X_{2d} \in B$ satisfies $\lambda_j y_j = z_j \le \lambda_j X_{2d, j}$, hence $y_j \le X_{2d, j}$, for every $j \in \{1, \dots, d\}$.
Since $B$ is a downset, $y \in B$.
\end{proof}

\subsection{Sub-lemma 4.3: Finitary signed-bipyramid packing contradiction}

\begin{lemma}[Residue injectivity contradicts the inner scaled simplex]
\label{lem:no-mesh-sdr}
There do not exist $d \ge 2$, integers $m > 0$ and $\beta > 0$, a finite subset $B \subseteq \N^d$ of cardinality $|B| = m$, and positive integer weights $g \in \N_{>0}^d$ such that:
\begin{enumerate}
\item $w_g(x) \le \beta$ for all $x \in B$;
\item the residue map $x \mapsto w_g(x) \bmod m$ is injective on $B$;
\item $\lambda_i := g_i / \beta < \gamma_d$ for all $i \in \{1, \dots, d\}$;
\item every $y \in \N^d$ with $w_\lambda(y) \le t_d$ belongs to $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose for contradiction that such $B$ and $g$ exist.
Introduce the integer scaling parameters
\[
S_0 := 131072\, d(d+1), \qquad N := S_0 \beta, \qquad A_i := S_0 g_i \quad (1 \le i \le d),
\]
and the integer signed-bipyramid half-height
\[
H_s := \bigl(65536\, d(d+1) - 4096(d+1) - 1024\, d\bigr)\beta.
\]
From $g_i/\beta < \gamma_d = 1/(128\, d(d+1))$ we obtain $128\, d(d+1) g_i < \beta$, and multiplying by $1024$ gives $A_i < 1024\beta$ for every $i$.
Also $H_s \ge d$ (since $d \ge 2$ and $\beta \ge 1$), and direct algebra gives
\begin{equation}
\label{eq:Hs-identity}
2(H_s + 1024\, d\beta) = \bigl(131072\, d(d+1) - 8192(d+1)\bigr)\beta = N\, t_d.
\end{equation}
Hence hypothesis~(4) translates into integer form: every $y \in \N^d$ with $\sum_{i=1}^d A_i y_i \le 2(H_s + 1024\, d\beta)$ belongs to $B$.

Define the discrete signed bipyramid
\[
K^{\Z}_{H_s} := \left\{ k \in \Z^d : \sum_{i=1}^d k^+_i \le H_s \ \text{and}\ \sum_{i=1}^d k^-_i \le H_s \right\}.
\]

\emph{Step 1: Upper bound $|K^{\Z}_{H_s}| \le m \prod_{i=1}^d A_i$.}
For each $k \in K^{\Z}_{H_s}$ and $i \in \{1, \dots, d\}$, apply Euclidean division $k_i = A_i q_i + r_i$ with $q_i \in \Z$ and $0 \le r_i < A_i$.
If $q_i \ge 0$, then $k_i \ge 0$ and $A_i q^+_i = A_i q_i \le k_i = k^+_i$; if $q_i < 0$, then $A_i q^-_i = -A_i q_i = -k_i + r_i < k^-_i + A_i < k^-_i + 1024\beta$.
Summing over $i = 1, \dots, d$ shows that the quotient vector $q(k) := (q_1, \dots, q_d) \in \Z^d$ satisfies
\[
\sum_{i=1}^d A_i q(k)^+_i \le H_s \le H_s + 1024\, d\beta,
\qquad
\sum_{i=1}^d A_i q(k)^-_i \le H_s + 1024\, d\beta.
\]
Let $Q_{\mathrm{set}} := \{q(k) : k \in K^{\Z}_{H_s}\} \subseteq \Z^d$, and consider $\varphi_{\Z} \colon Q_{\mathrm{set}} \to \Z/m\Z$ given by $\varphi_{\Z}(q) = \sum_{i=1}^d g_i q_i \bmod m$.
We claim that $\varphi_{\Z}$ is injective on $Q_{\mathrm{set}}$.
Indeed, if $q^{(1)}, q^{(2)} \in Q_{\mathrm{set}}$ satisfy $\varphi_{\Z}(q^{(1)}) = \varphi_{\Z}(q^{(2)})$, set $y^+ := (q^{(1)} - q^{(2)})^+ \in \N^d$ and $y^- := (q^{(1)} - q^{(2)})^- \in \N^d$.
Coordinatewise, $y^+_i \le (q^{(1)}_i)^+ + (q^{(2)}_i)^-$ and $y^-_i \le (q^{(2)}_i)^+ + (q^{(1)}_i)^-$, so
\[
\sum_{i=1}^d A_i y^+_i \le 2(H_s + 1024\, d\beta),
\qquad
\sum_{i=1}^d A_i y^-_i \le 2(H_s + 1024\, d\beta).
\]
By~\eqref{eq:Hs-identity} and hypothesis~(4), both $y^+$ and $y^-$ belong to $B$.
Since $w_g(y^+) - w_g(y^-) \equiv \varphi_{\Z}(q^{(1)}) - \varphi_{\Z}(q^{(2)}) \equiv 0 \pmod m$, residue injectivity on $B$ forces $y^+ = y^-$, hence $q^{(1)} = q^{(2)}$.
Therefore $|Q_{\mathrm{set}}| \le |\Z/m\Z| = m$.
Because the map $k \mapsto (q(k), (k_1 \bmod A_1, \dots, k_d \bmod A_d))$ injects $K^{\Z}_{H_s}$ into $Q_{\mathrm{set}} \times \prod_{i=1}^d \{0, \dots, A_i - 1\}$, we conclude
\begin{equation}
\label{eq:KZ-ub1}
|K^{\Z}_{H_s}| \le m \prod_{i=1}^d A_i.
\end{equation}

\emph{Step 2: Packing $B \times \prod_{i=1}^d \{0, \dots, A_i - 1\}$ into a simplex.}
Set $U_s' := N + 1024\, d\beta - d$ (note $U_s' \ge 0$ since $d \le 1024\, d\beta$).
For $(x, r) \in B \times \prod_{i=1}^d \{0, \dots, A_i - 1\}$, define $p(x, r) \in \N^d$ by $p(x, r)_i := A_i x_i + r_i$.
By uniqueness of Euclidean division, $p$ is injective.
Moreover, by hypothesis~(1) we have $\sum_{i=1}^d A_i x_i = S_0 w_g(x) \le S_0 \beta = N$, and since $r_i + 1 \le A_i \le 1024\beta$ we have $\sum_{i=1}^d r_i \le 1024\, d\beta - d$, so $\sum_{i=1}^d p(x, r)_i \le U_s'$, i.e.\ $p(x, r) \in P_{U_s'}$.
Consequently,
\begin{equation}
\label{eq:mProd-ub}
d!\, |K^{\Z}_{H_s}| \le d!\, m \prod_{i=1}^d A_i \le d!\, |P_{U_s'}| = d! \binom{U_s' + d}{d} \le (U_s' + d)^d = (N + 1024\, d\beta)^d.
\end{equation}

\emph{Step 3: Orthant lower bound on $d!\, |K^{\Z}_{H_s}|$.}
For each subset $I \subseteq \{1, \dots, d\}$ of size $|I| = s$, let $O_I \subseteq K^{\Z}_{H_s}$ consist of the integer vectors $k \in \Z^d$ with $k_i \ge 1$ for $i \in I$, $k_i \le -1$ for $i \notin I$, $\sum_{i \in I} k_i \le H_s$, and $\sum_{i \notin I} (-k_i) \le H_s$.
The $2^d$ orthants $O_I$ are pairwise disjoint inside $K^{\Z}_{H_s}$.
Shifting each coordinate toward zero by $1$ puts $O_I$ in bijection with $P_{s, H_s - s} \times P_{d-s, H_s - (d-s)}$ (with the convention $|P_{0, h}| = 1$), so
\[
|O_I| = \binom{H_s}{s} \binom{H_s}{d - s}.
\]
Using the elementary bound $r! \binom{H_s}{r} = \prod_{j=0}^{r-1} (H_s - j) \ge (H_s - d)^r$ for $0 \le r \le d$ (valid since $H_s \ge d$), we obtain
\[
d!\, |O_I| = \binom{d}{s} \cdot s!\binom{H_s}{s} \cdot (d - s)!\binom{H_s}{d - s} \ge \binom{d}{s} (H_s - d)^d.
\]
Summing over all $I \subseteq \{1, \dots, d\}$ and applying Vandermonde's identity $\sum_{s=0}^d \binom{d}{s}^2 = \binom{2d}{d}$ yields
\begin{equation}
\label{eq:KZ-lb}
\binom{2d}{d} (H_s - d)^d \le d!\, |K^{\Z}_{H_s}|.
\end{equation}

\emph{Step 4: Exact rational contradiction.}
Combining~\eqref{eq:KZ-lb} and~\eqref{eq:mProd-ub} and dividing by $N^d > 0$ gives
\begin{equation}
\label{eq:ratio-ineq}
\frac{\binom{2d}{d}}{2^d} \cdot \left(\frac{2(H_s - d)}{N}\right)^d
\le \left(\frac{N + 1024\, d\beta}{N}\right)^d
= \left(1 + \frac{1}{128(d + 1)}\right)^d.
\end{equation}
We bound each of the three factors cleanly for all $d \ge 2$:
\begin{itemize}
\item \emph{Central binomial ratio:} $\binom{2d}{d}/2^d \ge 3/2$.
Indeed, at $d = 2$ it equals $6/4 = 3/2$, and incrementing $d \mapsto d + 1$ multiplies it by $\frac{2d+1}{d+1} > 1$.
\item \emph{Lower power via Bernoulli's inequality:} Direct expansion gives
\[
2(H_s - d) \cdot 128 d - (128 d - 11) N
= 128 d \bigl((1024 d + 3072)(\beta - 1) + (1022 d + 3072)\bigr) > 0,
\]
so $\frac{2(H_s - d)}{N} \ge 1 - \frac{11}{128 d}$.
By Bernoulli's inequality $(1 - x)^d \ge 1 - d x$ (valid for $0 \le x = \frac{11}{128 d} \le 1$),
\[
\left(\frac{2(H_s - d)}{N}\right)^d \ge 1 - d \cdot \frac{11}{128 d} = \frac{117}{128}.
\]
\item \emph{Upper power by telescoping:} For each $j \in \{0, \dots, d - 1\}$,
\[
1 + \frac{1}{128(d + 1)} \le \frac{128(d + 1) - j}{128(d + 1) - j - 1},
\]
so taking the product over $j = 0, \dots, d - 1$ telescopes to
\[
\left(1 + \frac{1}{128(d + 1)}\right)^d \le \frac{128(d + 1)}{128(d + 1) - d}
= \frac{128 d + 128}{127 d + 128} \le \frac{128}{127}.
\]
\end{itemize}
Substituting these three bounds into~\eqref{eq:ratio-ineq} yields
\[
\frac{351}{256} = \frac{3}{2} \cdot \frac{117}{128} \le \frac{128}{127},
\]
which is false ($351 \cdot 127 = 44577 > 32768 = 256 \cdot 128$).
\end{proof}

\begin{remark}[Geometric intuition behind Sub-lemma~\ref{lem:no-mesh-sdr}]
\label{rem:continuum}
In continuum coordinates $u_i = \lambda_i x_i$, the downset $B$ represents $m$ lattice points of mesh $\prod_i \lambda_i$ inside the standard $d$-simplex $\Delta = \{u \ge 0 : \sum u_i \le 1\}$ (volume $1/d!$), and covering each $u \in \lambda B$ by the disjoint coordinate box $u + \prod_i [0, \lambda_i) \subseteq (1 + d\gamma_d)\Delta$ gives $m \prod_i \lambda_i \le (1 + d\gamma_d)^d / d! \le \frac{128}{127\, d!}$.
On the other hand, if $B$ contains all lattice points in $t_d \Delta$, then the signed bipyramid $K = \{u \in \R^d : \|u^+\|_1 \le t_d/2,\ \|u^-\|_1 \le t_d/2\}$ has difference set $K - K$ whose positive and negative parts both lie in $t_d \Delta$; residue injectivity on $B$ therefore forces $K$ to inject modulo the residue lattice of covolume $m \prod_i \lambda_i$, giving $\operatorname{vol}(K) \le m \prod_i \lambda_i$.
The exact volume of $K$ is $\frac{1}{d!}\binom{2d}{d} (t_d/2)^d$, exceeding $\operatorname{vol}(\Delta) = 1/d!$ by the factor $\frac{\binom{2d}{d}}{2^d} t_d^d \ge \frac{3}{2}\bigl(1 - \frac{1}{16}\bigr) = \frac{45}{32} > \frac{128}{127}$ for every $d \ge 2$ (by $\binom{2d}{d}/2^d \ge 3/2$ and Bernoulli's inequality $t_d^d \ge 1 - 1/16$).
(Notice that at $d = 1$, $\binom{2}{1}/2^1 = 1$, reflecting the absence of a strict gap at $e = 2$.)
The proof of Lemma~\ref{lem:no-mesh-sdr} implements this volume comparison purely in finite integer arithmetic without Lebesgue measure.
\end{remark}

\subsection{The Uniform Relative Deficit Theorem}

\begin{theorem}[Uniform relative deficit $\eta \ge \delta_{e-1}$]
\label{thm:uniform-deficit}
Let $S$ be a numerical semigroup with embedding dimension $e = d + 1 \ge 3$ ($d \ge 2$) and multiplicity $m = m(S) > e$.
Then the normalized fiber-endpoint defect $\eta(S) = H(B(S, g), g, \beta)/(m\beta)$ satisfies
\[
\eta(S) \ge \delta_d.
\]
\end{theorem}

\begin{proof}
We split into two cases according to whether $m \le M_0(d)$.
If $m \le M_0(d)$, then Corollary~\ref{cor:eta-1-over-2m} and~\eqref{eq:constants-main} give
\[
\eta(S) \ge \frac{1}{2m} \ge \frac{1}{2 M_0(d)} \ge \delta_d.
\]
If $m > M_0(d)$, suppose for contradiction that $\eta(S) < \delta_d$.
Set $\lambda_i := g_i/\beta > 0$ for $1 \le i \le d$, so $w_\lambda(x) \le 1$ on $B = B(S, g)$ and $H(B, \lambda, 1)/m = \eta(S) < \delta_d$.
By Lemma~\ref{lem:all-mesh-small}, $\lambda_i < \gamma_d$ for every $i$.
By Lemma~\ref{lem:mesh-simplex-in-B}, every $y \in \N^d$ with $w_\lambda(y) \le t_d$ belongs to $B$.
Together with $|B| = m$, $w_g(x) \le \beta$ on $B$, and residue injectivity on $B$ (Lemma~\ref{lem:downset-identities}(1)), this contradicts Lemma~\ref{lem:no-mesh-sdr}.
Therefore $\eta(S) \ge \delta_d$.
\end{proof}

\section{Conductor Cutoff and Proofs of the Main Theorems}
\label{sec:consequences}

To pass from the uniform relative deficit $\eta(S) \ge \delta_{e-1}$ to the strict density gap $n(S)/c(S) > 1/e + b_e$, we need only show that $m(S)/c(S)$ becomes arbitrarily small once $c(S)$ is large relative to $e(S)$.
This follows from a short factorization count on the interval $[c, 2c] \subseteq S$ (as in~\cite[Lemma~4]{zhai2011}).

\begin{lemma}[Factorization bound on the conductor]
\label{lem:conductor-factorization}
For every numerical semigroup $S$ with $m = m(S)$, $e = e(S)$, and $c = c(S)$,
\begin{equation}
\label{eq:conductor-factorization}
c + 1 \le \left(\left\lfloor \frac{2c}{m} \right\rfloor + 1\right)^e \le \left(1 + \frac{2c}{m}\right)^e.
\end{equation}
\end{lemma}

\begin{proof}
Write $\MinGen(S) = \{g_1, \dots, g_e\}$; each $g_i$ satisfies $g_i \ge m$.
Every integer $t \in [c, 2c]$ belongs to $S$, so we may choose a representation $t = \sum_{i=1}^e a_i(t) g_i$ with $a_i(t) \in \N$.
For each $i$, $m a_i(t) \le g_i a_i(t) \le t \le 2c$, so $a_i(t) \in \{0, 1, \dots, \lfloor 2c/m \rfloor\}$.
The map $t \mapsto (a_1(t), \dots, a_e(t))$ is injective on the $c + 1$ integers in $[c, 2c]$, giving $c + 1 \le (\lfloor 2c/m \rfloor + 1)^e \le (1 + 2c/m)^e$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-gap}]
Let $S$ be a numerical semigroup with $e = e(S) \ge 3$, $m = m(S) > e$, and $c = c(S) > C_e$, and set $d = e - 1 \ge 2$.
Since $C_e = (1 + 2e/\delta_d)^e - 1 > 0$, we have $c > 0$ and $\beta = c + m - 1 \ge c$.
By Lemma~\ref{lem:conductor-factorization} and $c > C_e$,
\[
\left(1 + \frac{2e}{\delta_d}\right)^e = C_e + 1 < c + 1 \le \left(1 + \frac{2c}{m}\right)^e.
\]
Taking $e$-th roots yields $2e/\delta_d < 2c/m$, i.e.
\begin{equation}
\label{eq:m-over-c-small}
\frac{m}{c} < \frac{\delta_d}{e}.
\end{equation}
Combining Lemma~\ref{lem:downset-identities}(3) with Theorem~\ref{thm:uniform-deficit} ($\eta(S) \ge \delta_d$) and $\beta \ge c$ gives
\[
n = \frac{\beta(1 + \eta)}{e} - \frac{m - 1}{2} \ge \frac{c(1 + \delta_d)}{e} - \frac{m - 1}{2}.
\]
Dividing by $c > 0$ and applying~\eqref{eq:m-over-c-small}, we obtain
\[
\frac{n}{c} \ge \frac{1 + \delta_d}{e} - \frac{1}{2}\cdot\frac{m}{c} + \frac{1}{2c}
> \frac{1 + \delta_d}{e} - \frac{\delta_d}{2e}
= \frac{1}{e} + \frac{\delta_d}{2e} = \frac{1}{e} + b_e.
\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finiteness}]
Let $V_e$ be the set of numerical semigroups $S$ with $e(S) = e$ and $e\, n(S) < c(S)$.
For $e = 0$, $V_0 = \emptyset$ since $e(S) \ge 1$.
For $e = 1$, $c(S) = 0$ by Proposition~\ref{prop:boundary-cases}(1), so $V_1 = \emptyset$.
For $e = 2$, $2 n(S) = c(S)$ by Proposition~\ref{prop:boundary-cases}(3), so $V_2 = \emptyset$.

Now assume $e \ge 3$, and set $C_{\mathrm{nat}} := \lfloor C_e \rfloor + 1$.
If $S \in V_e$, then $m(S) \neq e$ by Proposition~\ref{prop:boundary-cases}(2), so $m(S) > e$.
If $c(S) > C_e$, then Theorem~\ref{thm:main-gap} gives $n(S)/c(S) > 1/e + b_e > 1/e$, contradicting $e\, n(S) < c(S)$.
Hence every $S \in V_e$ satisfies $c(S) \le C_e < C_{\mathrm{nat}}$.
Because every numerical semigroup with conductor at most $C_{\mathrm{nat}}$ contains all integers $x \ge C_{\mathrm{nat}}$, the map $S \mapsto S \cap \{0, 1, \dots, C_{\mathrm{nat}} - 1\}$ injects $V_e$ into the finite power set of $\{0, 1, \dots, C_{\mathrm{nat}} - 1\}$.
Thus $V_e$ is finite.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zhai-limit}]
For any $e \ge 2$ and $M \in \N$, let $A(M, e) := \{n(S)/c(S) : e(S) = e,\ m(S) > M\}$.
By Proposition~\ref{prop:boundary-cases}(4), the interval semigroup $I_{\max(M+1, e), e}$ witnesses that $A(M, e)$ is nonempty.
Every element of $A(M, e)$ lies in $[0, 1]$ (since $0 \le n(S) \le c(S)$), so $F(M, e) = \inf A(M, e)$ is well-defined and satisfies $0 \le F(M, e) \le 1$.
Moreover, $M_1 \le M_2 \implies A(M_2, e) \subseteq A(M_1, e) \implies F(M_1, e) \le F(M_2, e)$, so $M \mapsto F(M, e)$ is nondecreasing and bounded above by $1$.

(1) If $e = 2$, then $2n(S) = c(S) > 0$ for every $S$ with $e(S) = 2$ by Proposition~\ref{prop:boundary-cases}(1) and~(3), so $A(M, 2) = \{1/2\}$ and $F(M, 2) = 1/2$ for every $M \in \N$.

(2) Let $e \ge 3$.
Since $M \mapsto F(M, e)$ is monotone nondecreasing and bounded above by $1$, its limit $L_e := \lim_{M \to \infty} F(M, e) = \sup_{M \in \N} F(M, e)$ exists in $\R$.
Set $M_{\mathrm{cut}} := \max(e,\, \lfloor C_e \rfloor + 1)$.
For any numerical semigroup $S$ with $e(S) = e$ and $m(S) > M_{\mathrm{cut}}$, we have $m(S) > e$ and $c(S) \ge m(S) > \lfloor C_e \rfloor + 1 > C_e$ (since $e \ge 3$ gives $c(S) > 0$, and if $c(S) < m(S)$ then $c(S) \in S \setminus \{0\}$ would contradict the minimality of $m(S)$).
By Theorem~\ref{thm:main-gap}, $n(S)/c(S) > 1/e + b_e$.
Taking the infimum over $A(M_{\mathrm{cut}}, e)$ gives $F(M_{\mathrm{cut}}, e) \ge 1/e + b_e$, and therefore
\[
L_e \ge F(M_{\mathrm{cut}}, e) \ge \frac{1}{e} + b_e > \frac{1}{e}.
\]
In particular, $L_e \neq 1/e$.
\end{proof}

\begin{remark}[Explicit evaluation of the constants]
\label{rem:fourth-branch}
For every $d \ge 2$, the fourth branch in~\eqref{eq:constants-main} strictly attains $\delta_d$:
indeed, $1/r_d = 16384\, d(d+1)^2$, so $1 + 1/r_d < 32768\, d^2(d+1)^2 = 2/\gamma_d^2$ and $2 < 128\, d^2(d+1) = d/\gamma_d$, whence $\frac{\gamma_d}{d}(\gamma_d^2/2)^d < \frac{1}{2 M_0(d)}$; likewise,
\[
\frac{\frac{\gamma_d}{d}(\gamma_d^2/2)^d}{2 v_d r_d}
= \frac{256(d+1)^2}{d} \left(\frac{1}{32768\, d^2(d+1)^2}\right)^d
\le \frac{256(d+1)^2}{d} \cdot \frac{1}{32768\, d^2(d+1)^2}
= \frac{1}{128 d^3} < 1,
\]
and $2 v_d r_d < v_d$.
Consequently, for all $d \ge 2$,
\[
\delta_d = \frac{\gamma_d}{d}\left(\frac{\gamma_d^2}{2}\right)^d = \frac{1}{2^d\, d \cdot \bigl(128\, d(d+1)\bigr)^{2d+1}},
\]
so $2e/\delta_{e-1}$ and $C_e = (1 + 2e/\delta_{e-1})^e - 1$ are exact positive integers for every $e \ge 3$.
Table~\ref{tab:constants} lists the exact rational values and orders of magnitude for $e = 3, 4, 5, 6$.
\end{remark}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\caption{Explicit constants~\eqref{eq:constants-aux}--\eqref{eq:constants-main} for $e = 3, 4, 5, 6$ ($d = e - 1$). Decimal approximations are rounded to four significant figures; the exact rational values are verified by \texttt{anc/verify\us wilf\us density\us gap.py}.}
\label{tab:constants}
\begin{tabular}{@{}ccccccc@{}}
\toprule
$e$ & $d$ & $\gamma_d$ & $r_d$ & $\delta_d$ & $b_e = \delta_d/(2e)$ & $C_e$ (digits, approx.) \\
\midrule
$3$ & $2$ & $1/768$ & $1/294912$ & $\approx 4.678 \times 10^{-16}$ & $\approx 7.797 \times 10^{-17}$ & $49$ digits ($\approx 2.109 \times 10^{48}$) \\
$4$ & $3$ & $1/1536$ & $1/786432$ & $\approx 2.066 \times 10^{-24}$ & $\approx 2.582 \times 10^{-25}$ & $99$ digits ($\approx 2.250 \times 10^{98}$) \\
$5$ & $4$ & $1/2560$ & $1/1638400$ & $\approx 3.309 \times 10^{-33}$ & $\approx 3.309 \times 10^{-34}$ & $168$ digits ($\approx 2.522 \times 10^{167}$) \\
$6$ & $5$ & $1/3840$ & $1/2949120$ & $\approx 2.335 \times 10^{-42}$ & $\approx 1.946 \times 10^{-43}$ & $257$ digits ($\approx 1.844 \times 10^{256}$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification, Reproducibility, and Disclosure}
\label{sec:verification}

\subsection{Lean~4 formalization and Palomar Registry certification}

Every numbered theorem, proposition, lemma, and corollary in Sections~\ref{sec:intro}--\ref{sec:consequences} is formalized in Lean~4~\cite{demouraullrich2021} (\texttt{v4.35.0}) on top of Mathlib~\cite{mathlib2020} (commit \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}), with zero \texttt{sorry}, zero \texttt{native\us decide}, and only Lean's three standard axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
The development lives in two synchronized public repositories:
\begin{itemize}
\item The source development \texttt{TruthMines/WilfKunzCertificates/Main.lean} ($5{,}484$ lines) and \texttt{Questions.lean} ($32$ lines) in \nolinkurl{tomato414941/truth-mines}\footnote{\raggedright\url{https://github.com/tomato414941/truth-mines/tree/6991af296312d4906e7ff47b24bccbff1e6a5af4}} (commit \texttt{6991af29}), under the namespace \texttt{TruthMines.\allowbreak WilfKunzCertificates}.
\item The standalone Palomar verification repository \nolinkurl{truth-mines/wilf-asymptotic-density-gap}\footnote{\raggedright\url{https://github.com/truth-mines/wilf-asymptotic-density-gap/tree/aa7f5881edacdd676a4834eaec435edde710855a}} (commit \texttt{aa7f5881}), which separates the problem statement file \texttt{Challenge.lean} (namespace \texttt{WilfDensityGap}) from the proof module and is independently kernel-checked and registered in the Palomar Registry~\cite{tanaka2026palomar} as \nolinkurl{PALOMAR-2026-12-11-000023} (version~1).\footnote{\raggedright\url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-11-000023&version=1}}
\end{itemize}

The Palomar specification defines a numerical semigroup directly as an \texttt{AddSubmonoid} of $\N$ whose complement is finite (\texttt{IsNumericalSemigroup S := (Set.univ \textbackslash\ (S : Set $\N$)).Finite}).
Its comparator configuration (\texttt{comparator.json} at commit \texttt{aa7f5881}) independently checks the $12$ headline theorem declarations in \texttt{Challenge.lean} (with an empty \texttt{definition\us names} list, as the interface definitions are inlined in \texttt{Challenge.lean} and matched by type equality against the proof module), including the minimal-generator characterization \texttt{isMinimalGen\us spec} and witness existence \texttt{exists\us numericalSemigroup\us with\us embeddingDim\us and\us multiplicity}.
Table~\ref{tab:formal-map} maps every numbered result in Sections~\ref{sec:intro}--\ref{sec:consequences} to its exact Lean declarations in both the source module and the Palomar challenge interface.

\begin{table}[tbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\caption{Exact correspondence between numbered results in this manuscript, the source Lean~4 module (\texttt{TruthMines.WilfKunzCertificates}), and the $12$ Palomar-verified theorem declarations in \texttt{PALOMAR-2026-12-11-000023} v1 (namespace \texttt{WilfDensityGap}). For Lemma~\ref{lem:conductor-factorization}, the two inequalities in~\eqref{eq:conductor-factorization} are proved as two separate declarations.}
\label{tab:formal-map}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}@{}}
\toprule
Manuscript result & Source declaration (\texttt{Main.lean} / \texttt{Questions.lean}) & Palomar v1 (\texttt{WilfDensityGap}) \\
\midrule
Minimal generators & \texttt{mem\us minGens\us iff} & \texttt{isMinimalGen\us spec} \\
Constants~\eqref{eq:constants-aux}--\eqref{eq:constants-main}, {$b_e > 0$} & \texttt{wilfGamma}, \texttt{wilfV}, \texttt{wilfR}, \texttt{wilfT}, \texttt{wilfM0}, \texttt{wilfDelta}, \texttt{wilfGap}, \texttt{conductorCutoff}, \texttt{wilfGap\us pos} & \texttt{wilfGap\us pos} (constants in \texttt{Challenge.lean}, except internal \texttt{wilfT}) \\
Prop.~\ref{prop:boundary-cases}(1)--(4) & \texttt{multiplicity\us eq\us one\us iff\us conductor\us eq\us zero}, \texttt{embeddingDim\us eq\us one\us iff\us conductor\us eq\us zero}, \texttt{one\us le\us embeddingDim}, \texttt{embeddingDim\us le\us multiplicity}, \texttt{conductor\us le\us multiplicity\us mul\us leftCount}, \texttt{wilf\us of\us multiplicity\us eq\us embeddingDim}, \texttt{two\us mul\us leftCount\us eq\us conductor\us of\us embeddingDim\us eq\us two}, \texttt{intervalSemigroup\us isNumerical}, \texttt{intervalSemigroup\us multiplicity\us and\us embeddingDim} & \texttt{wilf\us of\us multiplicity\us eq\us embeddingDim}, \texttt{two\us mul\us leftCount\us eq\us conductor\us of\us embeddingDim\us eq\us two}, \texttt{exists\us numericalSemigroup\us with\us embeddingDim\us and\us multiplicity} \\
Lemma~\ref{lem:apery-selmer} & \texttt{maxApery\us eq}, \texttt{two\us mul\us sum\us apery} & internal helper \\
Lemma~\ref{lem:downset-identities}(1)--(3) & \texttt{apery\us le\us maxApery}, \texttt{card\us aperyDownset}, \texttt{aperyDownset\us residue\us injOn}, \texttt{aperyDownset\us isDownset}, \texttt{unitVec\us mem\us aperyDownset}, \texttt{unnormDefectR\us eq}, \texttt{wilf\us surplus\us and\us leftCount\us identities} & internal helper \\
Lemma~\ref{lem:defect-half-beta} & \texttt{weighted\us downset\us defect\us ge\us half\us max} & internal helper \\
Lemma~\ref{lem:simplex-no-sdr} & \texttt{simplex\us not\us residue\us sdr} & internal helper \\
Cor.~\ref{cor:eta-1-over-2m} & \texttt{aperyDownset\us ne\us simplex}, \texttt{apery\us eta\us ge\us one\us div\us two\us mul\us multiplicity} & internal helper \\
Theorem~\ref{thm:quadratic-conductor} & \texttt{wilf\us of\us conductor\us ge\us quadratic\us threshold} & \texttt{wilf\us of\us conductor\us ge\us quadratic\us threshold} \\
Lemma~\ref{lem:all-mesh-small} & \texttt{all\us mesh\us lt\us gamma} & internal helper \\
Lemma~\ref{lem:mesh-simplex-in-B} & \texttt{refreshStep\us sum\us eq}, \texttt{refreshStep\us rounding}, \texttt{traj\us sum\us eq}, \texttt{mesh\us simplex\us subset\us downset} & internal helper \\
Lemma~\ref{lem:no-mesh-sdr} & \texttt{no\us mesh\us simplex\us residue\us sdr} & internal helper \\
Theorem~\ref{thm:uniform-deficit} & \texttt{apery\us eta\us ge\us wilfDelta} & internal helper \\
Lemma~\ref{lem:conductor-factorization} & \texttt{conductor\us succ\us le\us pow\us factorizations}, \texttt{conductor\us succ\us le\us pow\us rat} & internal helper \\
Theorem~\ref{thm:main-gap} & \texttt{strict\us wilf\us density\us gap}, \texttt{strict\us wilf\us density\us gap\us real} & \texttt{strict\us wilf\us density\us gap}, \texttt{strict\us wilf\us density\us gap\us real} \\
Theorem~\ref{thm:finiteness} & \texttt{finite\us wilf\us counterexamples\us fixed\us embedding\us dim}, \texttt{finiteWilf\allowbreak Counterexamples\allowbreak AtFixed\allowbreak EmbeddingDim\us proved} & \texttt{finite\us wilf\us counterexamples\us fixed\us embedding\us dim} \\
Theorem~\ref{thm:zhai-limit} & \texttt{zhaiF\us eq\us half\us of\us dim\us two}, \texttt{zhai\us limit\us exists\us and\us ge}, \texttt{zhai\us limit\us ne\us inv}, \texttt{zhaiLimiting\allowbreak DensityEquals\allowbreak Inverse\allowbreak EmbeddingDim\us refuted} & \texttt{zhaiF\us eq\us half\us of\us dim\us two}, \texttt{zhai\us limit\us exists\us and\us ge}, \texttt{zhai\us limit\us ne\us inv} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Ancillary verification script and reproducibility}

From the source repository (\nolinkurl{tomato414941/truth-mines}, commit \texttt{6991af29}), the Lean formalization builds and passes kernel axiom verification via:
\begin{verbatim}
lake build TruthMines.WilfKunzCertificates.Questions
python3 tools/verify_lean.py --compiled TruthMines/WilfKunzCertificates/*.lean
\end{verbatim}
As an independent numerical cross-check (not part of the formal trusted base), this manuscript includes the standard-library-only Python script \texttt{anc/verify\us wilf\us density\us gap.py}, executable under \texttt{python3 -E -B -O anc/verify\us wilf\us density\us gap.py} (all checks raise explicit \texttt{AssertionError} rather than relying on \texttt{assert} statements, so every check stays active under \texttt{-O}).
In exact rational arithmetic (\texttt{fractions.Fraction}), it independently verifies:
\begin{enumerate}
\item the constants $\gamma_d, v_d, r_d, t_d, M_0(d), \delta_d, b_e, C_e$, fourth-branch attainment for $2 \le d \le 20$, and the exact rational values, exact integer formula for $C_e$, digit counts, and exact four-significant-figure rounded entries in Table~\ref{tab:constants} for $e \in \{3, 4, 5, 6\}$;
\item the exact rational inequalities of Lemma~\ref{lem:no-mesh-sdr} ($\binom{2d}{d}/2^d \ge 3/2$, Bernoulli lower bound $\ge 117/128$, telescoping upper bound $\le 128/127$, and $351/256 > 128/127$) across $2 \le d \le 20$ and $\beta \in \{1, 2, 100\}$;
\item the sharpness witness of Remark~\ref{rem:lemma1-sharp} ($H = 1 = \beta/2$) and the Lemma~\ref{lem:simplex-no-sdr} cardinality inequality $|P_{h-1}| + |\Sigma_A| > |P_h|$ for $2 \le d, h \le 5$;
\item Selmer's identity~\eqref{eq:selmer}, the fiber-reflection identity~\eqref{eq:fiber-reflection}, the Wilf identities~\eqref{eq:wilf-identities}, both the floor and rational forms of the factorization bound~\eqref{eq:conductor-factorization} (including the trivial semigroup $S = \N$ at $c = 0$), the arbitrary-size Dijkstra Ap{\'e}ry solver on $(2, 10^{18} + 1)$, the boundary families $e = 2$ and $S_{e,h}$ ($3 \le e \le 5$, $1 \le h \le 3$, including $H = \frac{e(e-1)(e-2)}{2}$ and $en - c = 0$), the chain $\eta \ge 1/(2m) > \delta_{e-1}$ across $8$ non-maximal numerical semigroups, and the threshold $1776$ of Remark~\ref{rem:quad-example}.
\end{enumerate}

\subsection{Open questions}

Three natural directions remain open:
\begin{enumerate}
\item \emph{Exact value of Zhai's limit $L_e$ for $e \ge 4$ (and formal verification of $L_3 = \sqrt{2} - 1$).} Determine $L_e = \lim_{M \to \infty} F(M, e)$ for $e \ge 4$. For $e = 3$, Svoray~\cite[Theorem~4.7]{svoray2026} informally establishes $L_3 = \sqrt{2} - 1$, which remains to be machine-checked.
\item \emph{Effective improvements and formalization of sharper bounds on $b_e$ and $C_e$.} Formalize tighter stability bounds (such as those derived from~\cite[Lemmas~4.1--4.4]{svoray2026}) and seek sharper quantitative bounds reducing both fixed-dimension and global conductor cutoffs toward computationally reachable ranges.
\item \emph{Wilf's conjecture~\eqref{eq:wilf}.} Settle whether $c(S) \le e(S)\, n(S)$ holds for all numerical semigroups, closing the remaining finite conductor ranges ($c(S) \le C_e$ per fixed $e \ge 5$ formally, or the absolute conductor bound announced in~\cite[Theorem~A]{svoray2026} informally).
\end{enumerate}

\subsection{AI assistance disclosure}

In accordance with Hexagon's transparency norms, we record how AI systems contributed to this work.
The human contributor (Toru Tanaka) directed the research program, approved the publication scope, and takes responsibility for the submission; no human authorship of the proof or prose is claimed beyond sponsorship and oversight, and no independent human peer review has been performed yet.
AI coding and reasoning agents developed the uniform relative deficit proof, wrote the Lean~4 formalization and the ancillary Python cross-check, performed statement-fidelity and axiom audits against the Lean kernel, and drafted this manuscript (Google Gemini), while two independent cross-vendor models audited the mathematical proof, claim-to-Lean correspondence, ancillary verifier, and bibliography (Anthropic Claude via Claude Code, and OpenAI Codex using \texttt{gpt-6.2-sol}).
Every numbered theorem, proposition, lemma, and corollary in Sections~\ref{sec:intro}--\ref{sec:consequences} is machine-checked directly by the Lean~4 kernel without unverified external oracles, and the $12$ headline theorem declarations are independently certified in Palomar Registry entry \nolinkurl{PALOMAR-2026-12-11-000023} (version~1).
The boundary-sharpness computation for $S_{e,h}$ in Section~\ref{subsec:main-results}, the asymptotic recovery note at the end of Section~\ref{sec:apery-downset}, Remarks~\ref{rem:lemma1-sharp}, \ref{rem:quad-example}, \ref{rem:continuum}, and~\ref{rem:fourth-branch}, the decimal approximations in Table~\ref{tab:constants}, and the surrounding historical and comparative narrative prose are not part of the formal Lean proof.

\FloatBarrier
\bibliographystyle{plain}
\bibliography{references}

\end{document}